\documentclass[11pt]{amsart}
\usepackage{amssymb,amsmath,amsthm}
\usepackage[margin=1.1in]{geometry}
\usepackage{booktabs}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The minimum number of clues of a Takuzu puzzle grows linearly},pdfauthor={Ryosuke Morita}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\lean}[1]{\texttt{\detokenize{#1}}}
\newcommand{\clog}[1]{\lceil\log_2 #1\rceil}
\newcommand{\eps}{\varepsilon}

\title{The minimum number of clues of a Takuzu puzzle grows linearly}
\author{Ryosuke Morita}
\address{Independent Researcher}
\email{rmorita.personal@gmail.com}
\thanks{ORCID: \href{https://orcid.org/0009-0004-1984-8981}{0009-0004-1984-8981}}
\date{January 4, 2027}

\begin{document}

\begin{abstract}
A Takuzu (or Binairo) grid is a $2n\times2n$ array of zeros and ones in which every row and every column has $n$ ones,
no three consecutive cells of a row or column are equal, and the rows, as well as the columns, are pairwise different.
Let $a(n)$ be the least number of given cells that determine such a grid uniquely (OEIS A401261). We prove that
$a(n)\le 4n$ for every $n\ge1$ and that $2n<4a(n)+23\clog{n}+52$ for every $n$. So $a(n)$ grows linearly, and
$a(n)\ge(\frac12-\eps)n$ for every $\eps>0$ and all large $n$. By a longer argument we show that the coefficient $\frac12$ is not optimal: $a(n)\ge(\frac12+\frac1{2\cdot10^9})n$ for all large $n$. The upper bound is an explicit family of puzzles. For the lower bound we
rebuild a solution from copies and negated copies of its own rows and columns in such a way that room is left for a second solution. The
bookkeeping is done by finite certificates. All the theorems, including the finite checks, have been verified in Lean~4.
\end{abstract}

\maketitle

\section{Introduction}

\begin{definition}
Let $n\ge0$ and $N=2n$. A \emph{completed grid} of size $N$ is a map $B:\{1,\dots,N\}^2\to\{0,1\}$ such that
\begin{enumerate}
\item every row and every column contains exactly $n$ ones;
\item no three consecutive cells of a row or of a column are equal;
\item no two rows are equal and no two columns are equal.
\end{enumerate}
A \emph{puzzle} is a set $S$ of cells together with a value for each of them; the cells of $S$ with their values are the \emph{clues}. The puzzle is
\emph{uniquely solvable} if exactly one completed grid agrees with all the clues. The number $a(n)$ is the least number of clues of a uniquely solvable puzzle of size~$2n$. (A row may be equal to a column.)
\end{definition}

These puzzles are known as Takuzu, Binairo or binary puzzles. The sequence $a(n)$ is A401261 in the OEIS~\cite{OEIS}. It was contributed by
Kirill Khoruzhii in October 2026 with the values
\[
a(1),\dots,a(6)=1,\,4,\,5,\,7,\,8,\,10 .
\]
The numbers of completed grids are in the entry A253316. The six values are not proved here. We study the growth of $a(n)$.

\begin{theorem}\label{thm:upper}
For every $n\ge1$ there is a uniquely solvable puzzle of size $2n$, and $a(n)\le4n$.
\end{theorem}

\begin{theorem}\label{thm:lower}
For every $n\ge0$ we have $2n<4\,a(n)+23\clog{n}+52$, where $\clog{0}$ is read as $0$. In particular, for every $\eps>0$ we have $a(n)\ge(\frac12-\eps)n$ for all large~$n$.
\end{theorem}

For small $n$ the error terms of Theorem~\ref{thm:lower} are too large. It says nothing for $n\le106$, and the following bound is at least as good for $n\le367$.

\begin{theorem}\label{thm:third}
For every $n\ge0$ we have $n\le3\,a(n)+\clog{n}+2$.
\end{theorem}

The coefficient $\frac12$ in Theorem~\ref{thm:lower} is not optimal, although our improvement is very small.

\begin{theorem}\label{thm:above}
For all large $n$ we have $a(n)\ge\bigl(\frac12+\frac1{2\cdot10^9}\bigr)n$.
\end{theorem}

The statement gives no explicit bound for how large $n$ has to be, and we have not computed one. We have also not tried to find the best coefficient that the proof can give.

Thus $a(n)$ has linear growth, and
\[
\tfrac12<\tfrac12+\tfrac1{2\cdot10^9}\le\liminf_{n\to\infty}\frac{a(n)}n\le\limsup_{n\to\infty}\frac{a(n)}n\le4 .
\]
A puzzle of size $2n$ has $4n^2$ cells, so the proportion of cells that have to be given tends to zero like $1/n$.

Theorems~\ref{thm:upper}, \ref{thm:lower}, \ref{thm:third} and~\ref{thm:above} are proved in Lean~4 with Mathlib; Section~\ref{sec:lean} gives the names of the statements. Section~\ref{sec:lower} contains a proof of
Theorem~\ref{thm:lower} in words. It is complete except for Lemma~\ref{lem:cert}, a statement about a finite table, which is checked by a program and, independently, by
Lean's kernel. Section~\ref{sec:above} is an outline of the proof of Theorem~\ref{thm:above}; for the full proof we refer to the Lean code. Section~\ref{sec:upper} describes the construction for Theorem~\ref{thm:upper} and the structure of its proof; the finite checks are in Lean only.
Theorem~\ref{thm:third} has a simpler proof of the same kind, which we do not write out: only the Lean proof is given.

\subsection{Small sizes}\label{sec:small}
Search with a SAT solver gave puzzles with fewer clues than $4n$ for small $n$. Table~\ref{tab:small} lists the best upper bounds that we knew at the time of the registered commit (Section~\ref{sec:lean}). Later searches have given us puzzles with fewer clues for some of these $n$; they are not included in this version. The puzzles that we found are in the folder \lean{small/} of the
repository, with a program that checks that their solutions are unique. They are not part of the Lean proof, and we do not claim that they are optimal.

\begin{table}[ht]
\begin{tabular}{lcccccccc}
\toprule
$n$ & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14\\
\midrule
clues & 14 & 14 & 19 & 18 & 27 & 33 & 43 & 47\\
source & \cite{OEIS}* & here & here & \cite{OEIS}* & here & here & here & here\\
\bottomrule
\end{tabular}
\medskip
\caption{Upper bounds for $a(n)$. The entries marked * were reported first by Khoruzhii in the editing history of the OEIS entry (20 October 2026), together
with $a(8)\le15$. For $n=7$ our file has another puzzle with $14$ clues, and for $n=10$ our best has $20$.}\label{tab:small}
\end{table}

In the same place Khoruzhii writes that the computation of $a(6)$ took about $10$ CPU-years and that $a(7)$ would need about $10^7$ with the same methods. Khoruzhii also reports preliminary work that suggests the bound $a(n)<4n-8$ for $n>3$, and gives $a(n)\sim2n$ as a tentative intuition. So linear growth had been suggested before this work. On 25 November 2026 Khoruzhii added, in the same place, that they had not yet found an explicit construction, that in view of the recent progress on Latin squares~\cite{Bean} a construction for larger $n$ would not be a surprise, and that the local constraints of Takuzu may make the problem more difficult. Theorem~\ref{thm:upper} gives such a construction, with about $4n$ clues. By the table and the known values the bound $4n-8$ holds for $4\le n\le14$. We do not know a proof for all $n$. The coefficient $4$ is the
same as in Theorem~\ref{thm:upper}.

\subsection{Related work}
We found no earlier proof of a bound for $a(n)$ that is valid for all $n$; the search covered the OEIS, arXiv, the SeqFan mailing list, code repositories and the web, and it may have missed something.
Methods for solving binary puzzles are treated by Utomo and Makarim~\cite{UM}, and solvers and generators by Zandomeneghi, Findling and Kurz~\cite{ZFK}; for the relation to erasure codes see Utomo and Pellikaan~\cite{UP}.
The complexity of finding the fewest clues of a puzzle was studied by Demaine et al.~\cite{DMSWA}.

For related structures the minimum number of entries is much larger. According to a recent preprint of Bean~\cite{Bean}, the least number of entries that determine a Latin square of order $n$ is exactly $\lfloor n^2/4\rfloor$. According to a recent preprint of Li~\cite{Li}, Sudoku grids of size $n^2\times n^2$ also need a fixed proportion of their cells, namely $\Omega(n^4)$ clues.
For the usual $9\times9$ grid the minimum is~$17$~\cite{MTC}. Eppstein and Zhang~\cite{EZ} showed that most large Sudoku grids need almost all cells as clues.

The closest results that we know concern zero-one matrices of order $2n$ in which all rows and columns have sum $n$. Without the other two rules, the least number of entries that determine such a matrix among all of them is exactly $n^2$; this is due to Cavenagh~\cite{Cav}, as quoted in~\cite{CW}. Typical matrices with given sums need many
entries as well, by Bodkin, Liebenau and Wanless~\cite{BLW}. For $n\ge28$ our puzzles determine the grid without the rule that the lines are different (Section~\ref{sec:unique}). So the rule on three consecutive cells alone lowers the minimum from $n^2$ to at most $4n$ for these $n$.

We have not read the papers cited in this subsection in full. For \cite{Bean}, \cite{Li} and~\cite{CW} we rely on the abstracts, and we have not seen the text of~\cite{Cav}.

\section{The lower bound}\label{sec:lower}

Throughout this section $n\ge2$, $N=2n$, and the values $0,1$ are written as $-1,+1$. So the lines of a completed grid have sum $0$.
Let $B$ be a completed grid and $S$ a set of $m$ cells. Put $f=\clog{n}+1$. We show:

\begin{proposition}\label{prop:two}
If $N\ge4m+23f+29$, then at least two completed grids agree with $B$ on $S$.
\end{proposition}

This gives Theorem~\ref{thm:lower}: for a uniquely solvable puzzle with $m=a(n)$ clues we get $2n<4m+23f+29=4a(n)+23\clog{n}+52$. For $n\le1$ the theorem is clear.

\subsection{Reduction to one dimension}

\begin{lemma}\label{lem:line}
Let $X$ be a $\pm1$ matrix with $N$ rows $x_1,\dots,x_N$ and no three equal consecutive entries in any column, let $S$ be a set of $m$ cells of $X$, and let $N\ge4m+23f+29$. Then one can
assign to each $r\in\{1,\dots,N\}$ either a signed row $\eps_r x_{u_r}$ with $\eps_r=\pm1$, or the word ``free'', such that:
\begin{enumerate}
\item[(a)] the free places are $f$ pairs of the form $\{2j-1,2j\}$;
\item[(b)] if $(r,c)\in S$, then $r$ is not free and $\eps_r x_{u_r}$ agrees with $x_r$ in column $c$;
\item[(c)] for every $u$, the sum of the signs $\eps_r$ over all $r$ with $u_r=u$ is $0$;
\item[(d)] whatever vectors $w$ are chosen for the free pairs, if the two places of each pair are filled with $w$ and $-w$, no column has three equal consecutive entries.
\end{enumerate}
\end{lemma}

\begin{proof}[Proof of Proposition~\ref{prop:two} from Lemma~\ref{lem:line}]
Apply the lemma to $B$ and $S$. Let $W$ be the matrix obtained by filling every free pair with $x_1$ and $-x_1$. The rows of $W$ are signed rows of $B$, so no row of $W$ has three equal consecutive entries.
By (b), $W$ agrees with $B$ on $S$. Now apply the lemma to the transpose of $W$ and the transpose of $S$. We get signs $\delta_c$, indices $v_c$ and $f$ free pairs of columns.

Call a cell $(r,c)$ \emph{fixed} if neither its row nor its column is free. We define
\[
D(r,c)=\begin{cases}\eps_r\,\delta_c\,B(u_r,v_c)&\text{if $(r,c)$ is fixed},\\ (-1)^{r+c}\,z(\lceil r/2\rceil,\lceil c/2\rceil)&\text{otherwise,}\end{cases}
\]
with signs $z(p,q)=\pm1$, $1\le p,q\le n$, to be chosen. So the other cells form $2\times2$ blocks with a checkerboard pattern.

\emph{Clues.} If $(r,c)\in S$, then $(r,c)$ is fixed and $D(r,c)=\delta_cW(r,v_c)=W(r,c)=B(r,c)$.

\emph{Sums and consecutive cells.} Let row $r$ be fixed. In the columns that are not free its entries are $\delta_cW(r,v_c)$, and their sum is $0$ by (c). In each free pair of columns the two entries are opposite. So the sum is $0$, and
there are no three equal consecutive entries by (d). If row $r$ is free, its entries in the columns $2q-1,2q$ are opposite for every $q$; so the sum is $0$ and three consecutive entries are never equal. Columns are treated
in the same way, using the first application of the lemma.

\emph{Different lines.} Let $P$ and $Q$ be the sets of indices $\lceil r/2\rceil$ and $\lceil c/2\rceil$ of the free pairs of rows and columns; they have $f=g+1$ elements, where $g=\clog n$. Write $P=\{p_0,\dots,p_g\}$ and $Q=\{q_0,\dots,q_g\}$.
Since $n\le2^g$, there is an injective map $\gamma:\{1,\dots,n\}\to\{0,1\}^g$ with coordinates $\gamma_0,\dots,\gamma_{g-1}$ such that $\gamma(p_i)$ is the $i$-th unit vector for $i<g$ and $\gamma(p_g)=0$. Let $\gamma'$ be such a map for $q_0,\dots,q_g$. Put
\[
z(p,q_j)=(-1)^{\gamma_j(p)}\ (j<g),\qquad z(p,q_g)=1,\qquad z(p_i,q)=(-1)^{\gamma'_i(q)}\ (i<g),\qquad z(p_g,q)=1,
\]
and $z=1$ elsewhere. The definitions agree where they overlap. Take two rows with pair indices $p,p'$. If one of them is the upper and the other the lower row of its pair, they differ in the free pair of columns $q_g$, since $z(p,q_g)=z(p',q_g)$. Otherwise $p\ne p'$,
and they differ in the columns $q_j$ for some $j$ with $\gamma_j(p)\ne\gamma_j(p')$. Columns are treated in the same way.

So $D$ is a completed grid. If $z$ is replaced by $-z$, all the arguments remain valid, and we get a second completed grid, different from the first. Both agree with $B$ on $S$.
\end{proof}

\subsection{Laying rows}\label{sec:rules}
It remains to prove Lemma~\ref{lem:line}. We put $x_{-1}=x_1$, $x_0=-x_1$ and $x_{N+1}=-x_N$. The sequence $x_{-1},x_0,\dots,x_{N+1}$ still has no three equal consecutive entries in any column. We also write $v$ for
$x_1$ in a fixed role that does not depend on the place; $v$ is treated as a name of its own. For $r=1,2,\dots,N$ we choose a \emph{letter} for the place $r$ by the following table, in which a sign is called \emph{fitting} if the
letter agrees with $x_r$ at the clue.

\begin{center}
\begin{tabular}{ll}
\toprule
clues in row $r$ & possible letters at place $r$\\
\midrule
none & $\pm x_{r-1}$, $\pm x_r$, $\pm x_{r+1}$, $\pm v$, a star $*$, or one half of a free pair\\
one & $x_r$, and $\pm x_{r-1}$, $\pm x_{r+1}$, $\pm v$ with the fitting sign\\
two or more & $x_r$\\
\bottomrule
\end{tabular}
\end{center}

A star is a place to be filled later with an arbitrary signed row. The halves of a free pair are written $w,-w$, with a separate name $w$ for each pair. Three consecutive letters, including $x_{-1},x_0$ before the first place, must satisfy one of the following:
\begin{enumerate}
\item[(R1)] two of them are opposite: $y$ and $-y$ for the same name $y$;
\item[(R2)] they are $\eps x_{k-1},\eps x_k,\eps x_{k+1}$ or $\eps x_{k+1},\eps x_k,\eps x_{k-1}$ for some $k$ and $\eps=\pm1$.
\end{enumerate}
In both cases the three entries in a column are not all equal, whatever the stars and the free pairs contain.

\begin{remark}
The gain over simpler arguments comes from two choices: one clue in a row does not force the original row, since a neighbouring row with the right sign may be used, and all possible sequences of rows are treated by a finite enumeration instead of
by hand. For example, if the rows $r,\dots,r+3$ have at most one clue each and the signs fit, the letters $x_{r+1},x_{r+2},-x_{r+1},-x_{r+2}$ have sum zero.
\end{remark}

\subsection{Accounts}
After the letters for the places $1,\dots,r-1$ have been chosen, let $c_u$ be the sum of the signs of the letters with name~$x_u$, and $c_v$ the same for $v$. To reach (c) we have to put $|c_u|$ further copies of $\mp x_u$ on stars. These
copies are called \emph{debts}. We lay the rows in sections. In each section the sums start at $0$ and the debts are settled separately. We define
\[
\text{value}=3\cdot(\text{number of stars})-3\cdot(\text{number of debts}).
\]
A row with $k$ clues has \emph{excess} $1$, $-3$, $-7$ for $k=0$, $k=1$, $k\ge2$; so the excess is at least $1-4k$. By a \emph{kept end} after row $r-1$ we mean that the last letter is $x_{r-1}$ and the letter before it is $x_{r-2}$ or $-x_{r-1}$.
The letters $x_{-1},x_0$ are a kept end before row~$1$.

While a section is laid, its \emph{state} before place $r$ consists of the last two letters, described by their offset to $r$, and the sums $c_{r-1},c_r,c_v$, which are required to stay in $\{-1,0,1\}$. At this moment $c_{r+1}=0$, since no letter with
name $x_{r+1}$ could be used so far. The sum $c_{r-1}$ becomes final when the letter for place $r$ has been chosen, and then $3|c_{r-1}|$ is subtracted from the account; each star adds~$3$. The sums $c_r$, $c_{r+1}$ and $c_v$ stay open.

The possible fitting signs in a row with one clue are restricted by only one fact: $x_{r-1},x_r,x_{r+1}$ do not agree in the column of the clue. So there are eight \emph{types} of rows: no clue, two or more clues, and six types with one clue, given by the fitting signs of $x_{r-1}$ and $x_{r+1}$, not both $+$,
and of~$v$.

\begin{lemma}[finite check]\label{lem:cert}
There is a list of $117$ tables, each of which assigns integers to some states, with the following properties.
\begin{enumerate}
\item The first table assigns $0$ to the state with last letters $x_{r-2},x_{r-1}$ and all sums $0$, and nothing else.
\item For each table $V$ and each of the eight types $t$ there is a table $V'$ in the list such that for every entry $V'(s')=y'$ there are an entry $V(s)=y$ and an allowed letter that leads from $s$ to $s'$ in a row of type $t$ and changes the account by $d$, with
$y'\le y+d-\mathrm{excess}(t)$.
\item Each table has an entry $\ge-8$ at a state that is a kept end.
\end{enumerate}
Here a letter is allowed if it is in the row of the table in Section~\ref{sec:rules} that belongs to $t$ and is not half of a free pair, if it satisfies \textup{(R1)} or \textup{(R2)} together with the last two letters, and if the sums of the state stay in $\{-1,0,1\}$.
\end{lemma}

The tables have $392$ entries in total, and (2) amounts to $1979$ inequalities. They are listed in the file \lean{Takuzu/Lower/Cert.lean}, and the theorem \lean{TakuzuHalf.cert_ok} checks them in Lean's kernel. The program
\lean{generate/cert.py} finds the list: starting from the first table it computes, for each type, the best possible account for each new state, and keeps the tables that are minimal under entrywise comparison. The process stops. Then only the tables that are reached from the first one and the entries that are needed are kept.

\begin{lemma}\label{lem:block}
Suppose that there is a kept end after row $r-1$. Then a section for the next $\ell\ge0$ rows can be laid such that it has a kept end and its value is at least $E-17$, where $E$ is the sum of the excesses of these rows.
\end{lemma}

\begin{proof}
For $\ell=0$ there is nothing to do. Let the last two letters be $x_{r-2},x_{r-1}$. By Lemma~\ref{lem:cert}(1),(2) and induction, there is for each $k\le\ell$ a table $V$ in the list such that every state $s$ in $V$ can be reached after $k$ rows with an account of at least $V(s)$ plus the sum
of the excesses of these rows. By (3), for $k=\ell$ we reach a kept end with an account of at least $E-8$. The three open sums cost at most $3\cdot3=9$. If the last two letters are $-x_{r-1},x_{r-1}$, the same choices are allowed, since (R1) then holds for
the first triple, and the second triple does not contain the first of these letters.
\end{proof}

\begin{lemma}\label{lem:pair}
Let $p$ be odd, $p+5\le N$, and let the rows $p+1,\dots,p+4$ have no clue. Suppose that there is a kept end after row $p-1$. Then
\[
x_p,\ -x_p,\ w,\ -w,\ -x_{p+5},\ x_{p+5}
\]
can be placed at $p,\dots,p+5$. This section has value $0$ and a kept end, and contains one free pair.
\end{lemma}

\begin{proof}
The rows $p$ and $p+5$ keep their own letters, so clues in them do no harm. If the two letters before are $x_{p-2},x_{p-1}$, the first triple satisfies (R2); otherwise it satisfies (R1). All other triples contain two opposite letters. The signs of $x_p$ and of $x_{p+5}$ have sum zero. The free pair is at $p+2,p+3$, and $p+2$ is odd.
\end{proof}

\subsection{Finding places for the free pairs}
We say that there is a \emph{gap} at $p$ if $p$ is odd and the rows $p+1,\dots,p+4$ have no clue. Rows after the last one are regarded as rows without clue.

\begin{lemma}\label{lem:gap}
Let $r\ge q\ge1$ with $q$ odd, and suppose that there is no gap at any $p$ with $q\le p<r+\ell$. Then the sum of the excesses of the rows $r,\dots,r+\ell-1$ is at most $4$ if $r$ is odd and at most $3$ if $r$ is even.
\end{lemma}

\begin{proof}
We use induction on $\ell$. Every excess is at most $1$, and at most $-3$ for a row with a clue. Let $r$ be odd. If $\ell\le4$, we are done. Otherwise, as there is no gap at $r$, there is $i\in\{1,2,3,4\}$ such that row $r+i$ has a clue. The rows before it contribute at most $i$, this row at most $-3$, and the
remaining rows, by induction, at most $4$ if $i$ is odd and at most $3$ if $i$ is even. The sum is at most $4$ in each case. Let $r$ be even; then $r-1\ge q$ is odd. If $\ell\le3$, we are done. Otherwise, as there is no gap at $r-1$, there is $i\in\{0,1,2,3\}$ such that row $r+i$ has
a clue. The rows before it contribute at most $i$, this row at most $-3$, and the rest at most $4$ if $i$ is even and at most $3$ if $i$ is odd. The sum is at most $3$ in each case.
\end{proof}

\begin{lemma}\label{lem:greedy}
Let $E$ be the sum of the excesses of all rows. If $E\ge10f$, then all rows can be laid such that there are exactly $f$ free pairs and the total value is at least $E-23f-17$.
\end{lemma}

\begin{proof}
We start with the kept end $x_{-1},x_0$ and repeat the following step $f$ times. Let the next row be $r$, with $r$ odd, and let the rows $r,\dots,N$ have total excess at least~$10$. Then there is a gap at some $p\ge r$ with $p+5\le N$: otherwise, by Lemma~\ref{lem:gap} applied to the rows $r,\dots,N-5$, these rows have total excess at most $4$ and the last five at most $5$, a contradiction. (There are at least ten rows left, as every excess is
at most $1$.) Take the smallest such $p$. By Lemma~\ref{lem:gap} the rows $r,\dots,p-1$ have total excess at most~$4$. Lay them by Lemma~\ref{lem:block} and the rows $p,\dots,p+5$ by Lemma~\ref{lem:pair}. The rows used in this step have total excess at most $10$, and the value of the step is at least this excess minus
$17+6=23$. The next row $p+6$ is odd. After the $f$ steps lay the remaining rows by Lemma~\ref{lem:block}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:line}]
We have $E\ge N-4m\ge23f+29$, so Lemma~\ref{lem:greedy} applies, and the total value is at least $N-4m-23f-17\ge0$. (For the value to be non-negative it is enough that $N\ge4m+23f+17$. The Lean proof charges the two letters $x_{-1},x_0$ twice, which explains the constant $29$. We have not tried to optimise the constants.) Hence there are at least as many stars as debts.
Settle all debts by putting the required signed rows on stars. For each name the sum of the signs is now $0$. The number of remaining stars is even, since $N$ is even, the free pairs occupy $2f$ places, and the signed rows come in cancelling pairs. Put $x_1$ on half of them and $-x_1$ on the other half. Finally, replace the names $v,x_{-1},x_0,x_{N+1}$ by
the signed rows $x_1,x_1,-x_1,-x_N$; the sums remain $0$.

Now (a) and (c) hold. Stars are only used in rows without clue, so (b) follows from the table in Section~\ref{sec:rules}. Since (R1) and (R2) do not involve stars, (d) holds.
\end{proof}

\begin{remark}\label{rem:four}
The coefficient $4$ in Lemma~\ref{lem:line} cannot be replaced by a smaller one, even for completed grids. Let $N=8t$ with $t\ge2$, and let $\omega$ be the cyclic word $({+}{+}{-}{+}{-})^t({+}{-}{-})^t$. The matrix of all cyclic shifts of $\omega$ is a completed grid. Take as $S$ the
$m=2t=N/4$ cells of the first column, which reads $\omega$, in the pairs ${+}{+}$. Consider signs and free pairs with (a)--(d), for any number of free pairs. By (d) and the clues, the first $5t-2$ entries of the new first column are forced to be those of $\omega$ and not free; their sum is $t$. By (c) the remaining $3t+2$ entries have sum $-t$.
Let $k$ of the remaining pairs of places be free. They contribute $0$. By (d), two consecutive places next to a free pair have opposite entries, and three consecutive entries have sum at least $-1$. Hence an interval of length $L$ between two free pairs, where $L$ is even by (a), has sum at least $-L/3$, and the first and the last interval have sum at least $-(L+2)/3$. So $-t\ge-(3t+2-2k+4)/3$, that is, $k\le3$, whereas the
lemma with a smaller coefficient would give $f=\clog{n}+1>3$ free pairs for large $t$. This is a limit of the method and not an upper bound for $a(n)$.
\end{remark}

\section{A coefficient above one half}\label{sec:above}

Theorem~\ref{thm:above} is proved in Lean. This section is an outline of that proof: it gives the statements and the ideas, but not all the details. Files and names are in Section~\ref{sec:lean}.

Let $N=2n$, let $B$ be a completed grid with values $\pm1$, and let $S$ be a set of $m\le(\frac14+\beta)N$ cells, where $\beta=\frac14\cdot10^{-9}$. We want two completed grids that agree with $B$ on~$S$, for all large $n$. This proves the theorem, since $(\frac14+\beta)N=(\frac12+\frac1{2\cdot10^9})n$.
By Remark~\ref{rem:four} this cannot be done with Lemma~\ref{lem:line} alone. In the example there, all clues are in one column. This is essentially the only obstacle, and it is treated separately.

We say that two vectors are in the same \emph{class} if they are equal or opposite. The rows of $B$ are different, so a class contains at most two rows of $B$, and likewise for columns. Let $\eta=10^{-4}$.
\begin{itemize}
\item \emph{Case 1:} there is a column $c$ such that fewer than $\eta N$ clues lie outside the columns in the class of $c$; or the same holds for a row.
\item \emph{Case 2:} for every row and for every column, at least $\eta N$ clues lie outside its class.
\end{itemize}

\subsection{The one-dimensional lemma with two colours}\label{sec:colour}
\begin{lemma}\label{lem:colour}
Let $0<\delta\le1$ and let $n$ be large enough in terms of $\delta$. Let $X$ be a $\pm1$ matrix with $N=2n$ rows $x_1,\dots,x_N$ and no three equal consecutive entries in any column, and let $S$ be a set of cells (the clues). Let $K$ be a set of $k$ rows that contains every row with two or more clues, and let $s$ be the number of the other rows with a clue.
Let these $s$ rows be coloured with two colours such that the clues of two rows of different colours are always in columns of different classes, and let $s'$ be the number of rows of the less frequent colour. If $10(k+s)\le3N$ and
\begin{equation}\label{eq:gain}
\theta N+\tfrac1{96}s'\ \ge\ (8\theta-\tfrac1{96})\,k+4\theta\,s+\tfrac{\delta}{96}N\qquad\text{for }\theta=\tfrac13\text{ and }\theta=\tfrac{17}{48},
\end{equation}
then the conclusion of Lemma~\ref{lem:line} holds with $f=\clog n+1$ free pairs, and every row in $K$ keeps its own letter $x_r$ with sign $+$.
\end{lemma}

Without the terms $\frac1{96}$ the condition would be $N\ge4(s+2k)$ up to $\delta$, as in Lemma~\ref{lem:line}. The gain comes from rows of both colours, and from rows in $K$. Three things are new in the proof.

\emph{New moves.} A row with one clue may be left open. Such a \emph{clued star} can later be filled with any signed row that agrees with the clue. Also, eight consecutive rows without clue may be left open together as a \emph{block of eight}. If $x_k,x_{k+1},x_{k+2}$ are owed with the same sign, then one of the three fits a given clued star, because the three entries in the column of the clue are not all equal; so this debt is paid with
one clued star and two stars. Four consecutive rows $x_k,\dots,x_{k+3}$ owed with the same sign can be paid with a block of eight.

\emph{Prices.} A star has price $1$, a clued star has price~$\mu$ and a block of eight has price~$p$; a debt costs $1$ for a single row, $2+\mu$ for three consecutive rows and $p$ for four. If the total is large enough for the three pairs $(\mu,p)=(-1,2),(1,2),(1,4)$, then all debts can be paid.
In addition, a row with one clue may be left open at price $0$. Such places are used in pairs of different colours: as the two clues are in columns of different classes, there are a row $x_u$ and a sign such that $\pm x_u$ fits the first clue and $\mp x_u$ the second one. So they cost nothing as long as both colours are used equally often. If $d$ is the difference of their numbers for the two colours, $d$ of them remain, each of which costs at most one star.
Hence six quantities have to be large: the total for each of the three pairs of prices, plus and minus~$d$.

\emph{Certificates and mixing.} Two certificates of the kind of Lemma~\ref{lem:cert} show that for every $(\mu,p)$ in the triangle spanned by the three pairs, for each choice of one of the two colours, and for every sequence of rows there is a way to lay these rows, with price-$0$ places only in rows of the chosen colour, such that the total is at least
\[
\theta\ell-(8\theta-\tfrac1{96})k-4\theta s+\tfrac1{96}s''-10.75 .
\]
Here $\ell$ is the number of these rows, $k$ and $s$ count those in $K$ and the others with a clue, $s''$ counts the latter with the chosen colour, and $\theta=\frac13$ if $p\le\frac{11}3$ and $\theta=\frac{17}{48}$ otherwise. The certificates have $434$ and $433$ tables, and their $27173$ inequalities are checked in Lean's kernel.
Now cut the rows into blocks of a large constant length. For every choice of non-negative weights of the six quantities, each block has a way of laying that is good for the weighted sum: the weights determine the prices and the colour. This gives a good total only if the weights are the same for all blocks, so we mix in two steps. First we choose $R$ layouts of all the blocks, one after another, where $R$ is a large constant; for each of them we give weight to those quantities that are behind in the sum of the layouts chosen before. Then the average of the $R$ layouts is large for all six quantities.
Secondly, we go through the blocks and choose for each block one of its $R$ layouts, again giving weight to those quantities that are behind the average. In this way we get one layout for which all six quantities are large; the loss is smaller than any fixed proportion of $N$ when the blocks are long, $R$ is large and $N$ is large.
Since $10(k+s)\le3N$, there are at least $f$ blocks with few rows that have a clue or are in $K$, and in $f$ of them we lay the rows by hand with one free pair each.

\subsection{Case 2}
Let $O$ be the set of clues in rows outside $K$. If at least $h$ clues in $O$ are outside the class of each given column, then the rows of these clues can be coloured such that both colours have at least $h/2$ rows: number the classes, and take the first threshold for which the classes up to it contain at least $h/2$ of the clues.

Let $K$ consist of the rows with two or more clues and of a small number of further rows with a clue (about $600\beta N$, or all of them if there are fewer). If many clues are in rows with two or more clues, then \eqref{eq:gain} holds without the term $\frac1{96}s'$: either there are many such rows and the term $\frac1{96}k$ is enough, or some of them have more than two clues, and then $s+2k$ is smaller than $m$ by enough. Otherwise most of the $\eta N$ clues outside any given class are in rows with one clue, and the colouring gives a large~$s'$. So Lemma~\ref{lem:colour} applies to the rows of $B$. As in the proof of Proposition~\ref{prop:two}, let $W$ be the new matrix
with the free pairs filled by $x_1$ and $-x_1$. The rows in $K$ are the same in $W$ and in $B$. If $K$ contains all rows with a clue, the assumption of Case 2 on rows applies to $W$ directly. Otherwise $K$ contains about $600\beta N$ rows with a clue, and at most two of them are in the same class. In both cases the clues of $W$ are spread over many classes of rows, and Lemma~\ref{lem:colour} applies to the transpose of $W$ as well. The rest of the proof is that of Proposition~\ref{prop:two}.

\subsection{Case 1}
By symmetry let $c$ be a column. Let $z=(z_1,\dots,z_N)$ be this column of $B$ and $x_1,\dots,x_N$ the rows of~$B$. At place $i$ we now put the row $z_iz_ux_u$ for some~$u$, or $z_ip$ for a ``free'' row $p$ with $p(c)=+1$. Then column $c$ of the new matrix is $z$ again, and all clues in column $c$ are respected, whatever the choice of the letters. The same holds for the column $\bar c$ opposite to $c$, if $B$ has one, with $p(\bar c)=-1$.

\emph{Rows.} At most places we take $u=1$. This is allowed, as $z$ has sum $0$ and no three equal consecutive entries. At the fewer than $\eta N$ rows with a clue outside the columns $c$ and $\bar c$, and near them, we take $u=i$, that is, the original row, or, at the ends of these intervals, a neighbouring row. Every other letter must occur with signs $z_i$ of sum~$0$. This is arranged with the following fact, which is checked for all words by Lean's kernel.

\begin{lemma}[finite check]\label{lem:gad}
Let $z_1,\dots,z_{18}$ be signs without three equal consecutive ones. If their sum is at most $0$, there is a set $A\subseteq\{3,\dots,16\}$ with $\sum_{i\in A}z_i=-1$ such that among any three consecutive places there are two with opposite signs which are both in $A$ or both not in~$A$. If the sum is at least $0$, the same holds with $+1$ instead of~$-1$.
\end{lemma}

So in a block of $18$ places a second letter can be used at the places in $A$, which changes its sum by $-1$ or by $+1$. As the sum of $z$ is $0$, there are enough blocks of both kinds. In the same way we insert $\clog n+2$ different free rows, and two further rows $x_u$ that are needed below.

\emph{Columns.} We apply Lemma~\ref{lem:colour} to the transpose of $B$ with an empty set of clues, where $K$ consists of $c$, $\bar c$, their neighbours in the pairs $\{2j-1,2j\}$, and the columns with a clue outside $c$ and $\bar c$. Since $k$ is small, there is plenty of room, and we get $\clog n+1$ free pairs of columns.

\emph{The two grids.} The free pairs of columns are filled with $2\times2$ checkerboards, and each free row has opposite entries in the columns $2j-1$ and $2j$ for every~$j$. Two of the free rows have the constant labels $0$ and $1$, and each of the other $\clog n$ has one binary digit of the number of the pair of columns; in the two pairs that contain $c$ and $\bar c$ the signs are already fixed and are the same in all free rows. So any two columns outside the free pairs are different; only to separate $c$ and $\bar c$ from the neighbours of $\bar c$ and $c$ we need the two rows $x_u$ mentioned above.

The checkerboards carry binary labels of the $n$ pairs of rows: one free pair of columns has a constant label, and each of the other $\clog n$ has one binary digit of the number of the pair of rows. So all rows are different, and so are the columns in the free pairs. Finally, for each pair of rows we multiply its checkerboards by a common sign. The rows remain different for every choice of these signs, because of the constant label. Given one of the two grids, a column in a free pair and a column outside the free pairs, at most one of the $2^n$ choices of these signs makes the two columns equal. So at most
$2(2n)^2$ choices are excluded, which is less than $2^n$ for large $n$, and all columns can be made different in both grids. The second grid arises from the first by changing the signs of all checkerboards.

\section{The upper bound}\label{sec:upper}

For $n\le27$ the Lean proof contains one puzzle with at most $4n$ clues for each $n$, with a list of deductions that leads to its solution. Let $n\ge28$ and $N=2n$.

\subsection{The grid} Figure~\ref{fig:board} shows the grid for $N=56$. Let $g(k)=1$ if $k\bmod4\in\{2,3\}$ and $g(k)=0$ otherwise, so $g$ is the periodic word $0011\,0011\dots$. We write $N=R+C$ with $R\le C$, where
\[
(R,C)=(4t+8,\;4t+8+4s)\ \text{for even $n$},\qquad (R,C)=(4t+9,\;4t+9+4s)\ \text{for odd $n$},
\]
with $s\in\{0,1\}$ and $t\ge5$. This covers all $n\ge28$. The grid is cut after row $C$ and after column $R$. Let $u,v\ge0$ be the distances of a cell from these two cuts.
\begin{itemize}
\item In the upper right square, of side $C$, and in the lower left square, of side $R$, the value is $g(u+v)$. So the grid has diagonal stripes of width two there.
\item The lower right part has the same kind of stripes far from its diagonal. Along the diagonal there is a band of width $9$ with period $4$, which joins the stripes on both sides. Near the centre and at the lower right corner, the band is replaced by a fixed block.
\item The upper left part is the mirror image of the lower right part in the antidiagonal of the grid.
\end{itemize}
The blocks and the band were found by computer. They are given by integers in the file \lean{Takuzu/Upper/Board.lean}.

\begin{figure}[ht]
\begin{tikzpicture}[scale=0.2]
\fill[black!22] (0,0) rectangle ++(2,-1);
\fill[black!22] (3,0) rectangle ++(1,-1);
\fill[black!22] (6,0) rectangle ++(1,-1);
\fill[black!22] (8,0) rectangle ++(1,-1);
\fill[black!22] (11,0) rectangle ++(2,-1);
\fill[black!22] (15,0) rectangle ++(2,-1);
\fill[black!22] (19,0) rectangle ++(2,-1);
\fill[black!22] (23,0) rectangle ++(2,-1);
\fill[black!22] (27,0) rectangle ++(2,-1);
\fill[black!22] (31,0) rectangle ++(2,-1);
\fill[black!22] (35,0) rectangle ++(2,-1);
\fill[black!22] (39,0) rectangle ++(2,-1);
\fill[black!22] (43,0) rectangle ++(2,-1);
\fill[black!22] (47,0) rectangle ++(2,-1);
\fill[black!22] (51,0) rectangle ++(2,-1);
\fill[black!22] (55,0) rectangle ++(1,-1);
\fill[black!22] (1,-1) rectangle ++(2,-1);
\fill[black!22] (4,-1) rectangle ++(2,-1);
\fill[black!22] (8,-1) rectangle ++(2,-1);
\fill[black!22] (12,-1) rectangle ++(2,-1);
\fill[black!22] (16,-1) rectangle ++(2,-1);
\fill[black!22] (20,-1) rectangle ++(2,-1);
\fill[black!22] (24,-1) rectangle ++(2,-1);
\fill[black!22] (28,-1) rectangle ++(2,-1);
\fill[black!22] (32,-1) rectangle ++(2,-1);
\fill[black!22] (36,-1) rectangle ++(2,-1);
\fill[black!22] (40,-1) rectangle ++(2,-1);
\fill[black!22] (44,-1) rectangle ++(2,-1);
\fill[black!22] (48,-1) rectangle ++(2,-1);
\fill[black!22] (52,-1) rectangle ++(2,-1);
\fill[black!22] (2,-2) rectangle ++(1,-1);
\fill[black!22] (4,-2) rectangle ++(2,-1);
\fill[black!22] (7,-2) rectangle ++(1,-1);
\fill[black!22] (9,-2) rectangle ++(2,-1);
\fill[black!22] (13,-2) rectangle ++(2,-1);
\fill[black!22] (17,-2) rectangle ++(2,-1);
\fill[black!22] (21,-2) rectangle ++(2,-1);
\fill[black!22] (25,-2) rectangle ++(2,-1);
\fill[black!22] (29,-2) rectangle ++(2,-1);
\fill[black!22] (33,-2) rectangle ++(2,-1);
\fill[black!22] (37,-2) rectangle ++(2,-1);
\fill[black!22] (41,-2) rectangle ++(2,-1);
\fill[black!22] (45,-2) rectangle ++(2,-1);
\fill[black!22] (49,-2) rectangle ++(2,-1);
\fill[black!22] (53,-2) rectangle ++(2,-1);
\fill[black!22] (0,-3) rectangle ++(1,-1);
\fill[black!22] (3,-3) rectangle ++(1,-1);
\fill[black!22] (6,-3) rectangle ++(2,-1);
\fill[black!22] (10,-3) rectangle ++(2,-1);
\fill[black!22] (14,-3) rectangle ++(2,-1);
\fill[black!22] (18,-3) rectangle ++(2,-1);
\fill[black!22] (22,-3) rectangle ++(2,-1);
\fill[black!22] (26,-3) rectangle ++(2,-1);
\fill[black!22] (30,-3) rectangle ++(2,-1);
\fill[black!22] (34,-3) rectangle ++(2,-1);
\fill[black!22] (38,-3) rectangle ++(2,-1);
\fill[black!22] (42,-3) rectangle ++(2,-1);
\fill[black!22] (46,-3) rectangle ++(2,-1);
\fill[black!22] (50,-3) rectangle ++(2,-1);
\fill[black!22] (54,-3) rectangle ++(2,-1);
\fill[black!22] (0,-4) rectangle ++(2,-1);
\fill[black!22] (4,-4) rectangle ++(2,-1);
\fill[black!22] (8,-4) rectangle ++(1,-1);
\fill[black!22] (11,-4) rectangle ++(2,-1);
\fill[black!22] (15,-4) rectangle ++(2,-1);
\fill[black!22] (19,-4) rectangle ++(2,-1);
\fill[black!22] (23,-4) rectangle ++(2,-1);
\fill[black!22] (27,-4) rectangle ++(2,-1);
\fill[black!22] (31,-4) rectangle ++(2,-1);
\fill[black!22] (35,-4) rectangle ++(2,-1);
\fill[black!22] (39,-4) rectangle ++(2,-1);
\fill[black!22] (43,-4) rectangle ++(2,-1);
\fill[black!22] (47,-4) rectangle ++(2,-1);
\fill[black!22] (51,-4) rectangle ++(2,-1);
\fill[black!22] (55,-4) rectangle ++(1,-1);
\fill[black!22] (1,-5) rectangle ++(2,-1);
\fill[black!22] (5,-5) rectangle ++(2,-1);
\fill[black!22] (8,-5) rectangle ++(2,-1);
\fill[black!22] (12,-5) rectangle ++(2,-1);
\fill[black!22] (16,-5) rectangle ++(2,-1);
\fill[black!22] (20,-5) rectangle ++(2,-1);
\fill[black!22] (24,-5) rectangle ++(2,-1);
\fill[black!22] (28,-5) rectangle ++(2,-1);
\fill[black!22] (32,-5) rectangle ++(2,-1);
\fill[black!22] (36,-5) rectangle ++(2,-1);
\fill[black!22] (40,-5) rectangle ++(2,-1);
\fill[black!22] (44,-5) rectangle ++(2,-1);
\fill[black!22] (48,-5) rectangle ++(2,-1);
\fill[black!22] (52,-5) rectangle ++(2,-1);
\fill[black!22] (2,-6) rectangle ++(2,-1);
\fill[black!22] (6,-6) rectangle ++(2,-1);
\fill[black!22] (9,-6) rectangle ++(2,-1);
\fill[black!22] (13,-6) rectangle ++(2,-1);
\fill[black!22] (17,-6) rectangle ++(2,-1);
\fill[black!22] (21,-6) rectangle ++(2,-1);
\fill[black!22] (25,-6) rectangle ++(2,-1);
\fill[black!22] (29,-6) rectangle ++(2,-1);
\fill[black!22] (33,-6) rectangle ++(2,-1);
\fill[black!22] (37,-6) rectangle ++(2,-1);
\fill[black!22] (41,-6) rectangle ++(2,-1);
\fill[black!22] (45,-6) rectangle ++(2,-1);
\fill[black!22] (49,-6) rectangle ++(2,-1);
\fill[black!22] (53,-6) rectangle ++(2,-1);
\fill[black!22] (0,-7) rectangle ++(1,-1);
\fill[black!22] (3,-7) rectangle ++(2,-1);
\fill[black!22] (7,-7) rectangle ++(1,-1);
\fill[black!22] (10,-7) rectangle ++(2,-1);
\fill[black!22] (14,-7) rectangle ++(2,-1);
\fill[black!22] (18,-7) rectangle ++(2,-1);
\fill[black!22] (22,-7) rectangle ++(2,-1);
\fill[black!22] (26,-7) rectangle ++(2,-1);
\fill[black!22] (30,-7) rectangle ++(2,-1);
\fill[black!22] (34,-7) rectangle ++(2,-1);
\fill[black!22] (38,-7) rectangle ++(2,-1);
\fill[black!22] (42,-7) rectangle ++(2,-1);
\fill[black!22] (46,-7) rectangle ++(2,-1);
\fill[black!22] (50,-7) rectangle ++(2,-1);
\fill[black!22] (54,-7) rectangle ++(2,-1);
\fill[black!22] (0,-8) rectangle ++(2,-1);
\fill[black!22] (4,-8) rectangle ++(2,-1);
\fill[black!22] (8,-8) rectangle ++(2,-1);
\fill[black!22] (12,-8) rectangle ++(1,-1);
\fill[black!22] (15,-8) rectangle ++(2,-1);
\fill[black!22] (19,-8) rectangle ++(2,-1);
\fill[black!22] (23,-8) rectangle ++(2,-1);
\fill[black!22] (27,-8) rectangle ++(2,-1);
\fill[black!22] (31,-8) rectangle ++(2,-1);
\fill[black!22] (35,-8) rectangle ++(2,-1);
\fill[black!22] (39,-8) rectangle ++(2,-1);
\fill[black!22] (43,-8) rectangle ++(2,-1);
\fill[black!22] (47,-8) rectangle ++(2,-1);
\fill[black!22] (51,-8) rectangle ++(2,-1);
\fill[black!22] (55,-8) rectangle ++(1,-1);
\fill[black!22] (1,-9) rectangle ++(2,-1);
\fill[black!22] (5,-9) rectangle ++(2,-1);
\fill[black!22] (9,-9) rectangle ++(2,-1);
\fill[black!22] (12,-9) rectangle ++(2,-1);
\fill[black!22] (16,-9) rectangle ++(2,-1);
\fill[black!22] (20,-9) rectangle ++(2,-1);
\fill[black!22] (24,-9) rectangle ++(2,-1);
\fill[black!22] (28,-9) rectangle ++(2,-1);
\fill[black!22] (32,-9) rectangle ++(2,-1);
\fill[black!22] (36,-9) rectangle ++(2,-1);
\fill[black!22] (40,-9) rectangle ++(2,-1);
\fill[black!22] (44,-9) rectangle ++(2,-1);
\fill[black!22] (48,-9) rectangle ++(2,-1);
\fill[black!22] (52,-9) rectangle ++(2,-1);
\fill[black!22] (2,-10) rectangle ++(2,-1);
\fill[black!22] (6,-10) rectangle ++(2,-1);
\fill[black!22] (10,-10) rectangle ++(2,-1);
\fill[black!22] (13,-10) rectangle ++(2,-1);
\fill[black!22] (17,-10) rectangle ++(2,-1);
\fill[black!22] (21,-10) rectangle ++(2,-1);
\fill[black!22] (25,-10) rectangle ++(2,-1);
\fill[black!22] (29,-10) rectangle ++(2,-1);
\fill[black!22] (33,-10) rectangle ++(2,-1);
\fill[black!22] (37,-10) rectangle ++(2,-1);
\fill[black!22] (41,-10) rectangle ++(2,-1);
\fill[black!22] (45,-10) rectangle ++(2,-1);
\fill[black!22] (49,-10) rectangle ++(2,-1);
\fill[black!22] (53,-10) rectangle ++(2,-1);
\fill[black!22] (0,-11) rectangle ++(1,-1);
\fill[black!22] (3,-11) rectangle ++(2,-1);
\fill[black!22] (7,-11) rectangle ++(2,-1);
\fill[black!22] (11,-11) rectangle ++(1,-1);
\fill[black!22] (14,-11) rectangle ++(2,-1);
\fill[black!22] (18,-11) rectangle ++(2,-1);
\fill[black!22] (22,-11) rectangle ++(2,-1);
\fill[black!22] (26,-11) rectangle ++(2,-1);
\fill[black!22] (30,-11) rectangle ++(2,-1);
\fill[black!22] (34,-11) rectangle ++(2,-1);
\fill[black!22] (38,-11) rectangle ++(2,-1);
\fill[black!22] (42,-11) rectangle ++(2,-1);
\fill[black!22] (46,-11) rectangle ++(2,-1);
\fill[black!22] (50,-11) rectangle ++(2,-1);
\fill[black!22] (54,-11) rectangle ++(2,-1);
\fill[black!22] (0,-12) rectangle ++(2,-1);
\fill[black!22] (4,-12) rectangle ++(2,-1);
\fill[black!22] (8,-12) rectangle ++(2,-1);
\fill[black!22] (12,-12) rectangle ++(2,-1);
\fill[black!22] (16,-12) rectangle ++(1,-1);
\fill[black!22] (19,-12) rectangle ++(2,-1);
\fill[black!22] (23,-12) rectangle ++(2,-1);
\fill[black!22] (27,-12) rectangle ++(2,-1);
\fill[black!22] (31,-12) rectangle ++(2,-1);
\fill[black!22] (35,-12) rectangle ++(2,-1);
\fill[black!22] (39,-12) rectangle ++(2,-1);
\fill[black!22] (43,-12) rectangle ++(2,-1);
\fill[black!22] (47,-12) rectangle ++(2,-1);
\fill[black!22] (51,-12) rectangle ++(2,-1);
\fill[black!22] (55,-12) rectangle ++(1,-1);
\fill[black!22] (1,-13) rectangle ++(2,-1);
\fill[black!22] (5,-13) rectangle ++(2,-1);
\fill[black!22] (9,-13) rectangle ++(2,-1);
\fill[black!22] (13,-13) rectangle ++(2,-1);
\fill[black!22] (16,-13) rectangle ++(2,-1);
\fill[black!22] (20,-13) rectangle ++(2,-1);
\fill[black!22] (24,-13) rectangle ++(2,-1);
\fill[black!22] (28,-13) rectangle ++(2,-1);
\fill[black!22] (32,-13) rectangle ++(2,-1);
\fill[black!22] (36,-13) rectangle ++(2,-1);
\fill[black!22] (40,-13) rectangle ++(2,-1);
\fill[black!22] (44,-13) rectangle ++(2,-1);
\fill[black!22] (48,-13) rectangle ++(2,-1);
\fill[black!22] (52,-13) rectangle ++(2,-1);
\fill[black!22] (2,-14) rectangle ++(2,-1);
\fill[black!22] (6,-14) rectangle ++(2,-1);
\fill[black!22] (10,-14) rectangle ++(2,-1);
\fill[black!22] (14,-14) rectangle ++(2,-1);
\fill[black!22] (17,-14) rectangle ++(2,-1);
\fill[black!22] (21,-14) rectangle ++(2,-1);
\fill[black!22] (25,-14) rectangle ++(2,-1);
\fill[black!22] (29,-14) rectangle ++(2,-1);
\fill[black!22] (33,-14) rectangle ++(2,-1);
\fill[black!22] (37,-14) rectangle ++(2,-1);
\fill[black!22] (41,-14) rectangle ++(2,-1);
\fill[black!22] (45,-14) rectangle ++(2,-1);
\fill[black!22] (49,-14) rectangle ++(2,-1);
\fill[black!22] (53,-14) rectangle ++(2,-1);
\fill[black!22] (0,-15) rectangle ++(1,-1);
\fill[black!22] (3,-15) rectangle ++(2,-1);
\fill[black!22] (7,-15) rectangle ++(2,-1);
\fill[black!22] (11,-15) rectangle ++(2,-1);
\fill[black!22] (15,-15) rectangle ++(1,-1);
\fill[black!22] (18,-15) rectangle ++(2,-1);
\fill[black!22] (22,-15) rectangle ++(2,-1);
\fill[black!22] (26,-15) rectangle ++(2,-1);
\fill[black!22] (30,-15) rectangle ++(2,-1);
\fill[black!22] (34,-15) rectangle ++(2,-1);
\fill[black!22] (38,-15) rectangle ++(2,-1);
\fill[black!22] (42,-15) rectangle ++(2,-1);
\fill[black!22] (46,-15) rectangle ++(2,-1);
\fill[black!22] (50,-15) rectangle ++(2,-1);
\fill[black!22] (54,-15) rectangle ++(2,-1);
\fill[black!22] (0,-16) rectangle ++(2,-1);
\fill[black!22] (4,-16) rectangle ++(2,-1);
\fill[black!22] (8,-16) rectangle ++(2,-1);
\fill[black!22] (12,-16) rectangle ++(2,-1);
\fill[black!22] (16,-16) rectangle ++(2,-1);
\fill[black!22] (20,-16) rectangle ++(1,-1);
\fill[black!22] (23,-16) rectangle ++(2,-1);
\fill[black!22] (27,-16) rectangle ++(2,-1);
\fill[black!22] (31,-16) rectangle ++(2,-1);
\fill[black!22] (35,-16) rectangle ++(2,-1);
\fill[black!22] (39,-16) rectangle ++(2,-1);
\fill[black!22] (43,-16) rectangle ++(2,-1);
\fill[black!22] (47,-16) rectangle ++(2,-1);
\fill[black!22] (51,-16) rectangle ++(2,-1);
\fill[black!22] (55,-16) rectangle ++(1,-1);
\fill[black!22] (1,-17) rectangle ++(2,-1);
\fill[black!22] (5,-17) rectangle ++(2,-1);
\fill[black!22] (9,-17) rectangle ++(2,-1);
\fill[black!22] (13,-17) rectangle ++(2,-1);
\fill[black!22] (17,-17) rectangle ++(2,-1);
\fill[black!22] (20,-17) rectangle ++(2,-1);
\fill[black!22] (24,-17) rectangle ++(2,-1);
\fill[black!22] (28,-17) rectangle ++(2,-1);
\fill[black!22] (32,-17) rectangle ++(2,-1);
\fill[black!22] (36,-17) rectangle ++(2,-1);
\fill[black!22] (40,-17) rectangle ++(2,-1);
\fill[black!22] (44,-17) rectangle ++(2,-1);
\fill[black!22] (48,-17) rectangle ++(2,-1);
\fill[black!22] (52,-17) rectangle ++(2,-1);
\fill[black!22] (2,-18) rectangle ++(2,-1);
\fill[black!22] (6,-18) rectangle ++(2,-1);
\fill[black!22] (10,-18) rectangle ++(2,-1);
\fill[black!22] (14,-18) rectangle ++(2,-1);
\fill[black!22] (18,-18) rectangle ++(2,-1);
\fill[black!22] (21,-18) rectangle ++(2,-1);
\fill[black!22] (25,-18) rectangle ++(2,-1);
\fill[black!22] (29,-18) rectangle ++(2,-1);
\fill[black!22] (33,-18) rectangle ++(2,-1);
\fill[black!22] (37,-18) rectangle ++(2,-1);
\fill[black!22] (41,-18) rectangle ++(2,-1);
\fill[black!22] (45,-18) rectangle ++(2,-1);
\fill[black!22] (49,-18) rectangle ++(2,-1);
\fill[black!22] (53,-18) rectangle ++(2,-1);
\fill[black!22] (0,-19) rectangle ++(1,-1);
\fill[black!22] (3,-19) rectangle ++(2,-1);
\fill[black!22] (7,-19) rectangle ++(2,-1);
\fill[black!22] (11,-19) rectangle ++(2,-1);
\fill[black!22] (15,-19) rectangle ++(2,-1);
\fill[black!22] (19,-19) rectangle ++(1,-1);
\fill[black!22] (22,-19) rectangle ++(2,-1);
\fill[black!22] (26,-19) rectangle ++(2,-1);
\fill[black!22] (30,-19) rectangle ++(2,-1);
\fill[black!22] (34,-19) rectangle ++(2,-1);
\fill[black!22] (38,-19) rectangle ++(2,-1);
\fill[black!22] (42,-19) rectangle ++(2,-1);
\fill[black!22] (46,-19) rectangle ++(2,-1);
\fill[black!22] (50,-19) rectangle ++(2,-1);
\fill[black!22] (54,-19) rectangle ++(2,-1);
\fill[black!22] (0,-20) rectangle ++(2,-1);
\fill[black!22] (4,-20) rectangle ++(2,-1);
\fill[black!22] (8,-20) rectangle ++(2,-1);
\fill[black!22] (12,-20) rectangle ++(2,-1);
\fill[black!22] (16,-20) rectangle ++(2,-1);
\fill[black!22] (20,-20) rectangle ++(2,-1);
\fill[black!22] (24,-20) rectangle ++(1,-1);
\fill[black!22] (27,-20) rectangle ++(2,-1);
\fill[black!22] (31,-20) rectangle ++(2,-1);
\fill[black!22] (35,-20) rectangle ++(2,-1);
\fill[black!22] (39,-20) rectangle ++(2,-1);
\fill[black!22] (43,-20) rectangle ++(2,-1);
\fill[black!22] (47,-20) rectangle ++(2,-1);
\fill[black!22] (51,-20) rectangle ++(2,-1);
\fill[black!22] (55,-20) rectangle ++(1,-1);
\fill[black!22] (1,-21) rectangle ++(2,-1);
\fill[black!22] (5,-21) rectangle ++(2,-1);
\fill[black!22] (9,-21) rectangle ++(2,-1);
\fill[black!22] (13,-21) rectangle ++(2,-1);
\fill[black!22] (17,-21) rectangle ++(2,-1);
\fill[black!22] (21,-21) rectangle ++(2,-1);
\fill[black!22] (24,-21) rectangle ++(2,-1);
\fill[black!22] (28,-21) rectangle ++(2,-1);
\fill[black!22] (32,-21) rectangle ++(2,-1);
\fill[black!22] (36,-21) rectangle ++(2,-1);
\fill[black!22] (40,-21) rectangle ++(2,-1);
\fill[black!22] (44,-21) rectangle ++(2,-1);
\fill[black!22] (48,-21) rectangle ++(2,-1);
\fill[black!22] (52,-21) rectangle ++(2,-1);
\fill[black!22] (2,-22) rectangle ++(2,-1);
\fill[black!22] (6,-22) rectangle ++(2,-1);
\fill[black!22] (10,-22) rectangle ++(2,-1);
\fill[black!22] (14,-22) rectangle ++(2,-1);
\fill[black!22] (18,-22) rectangle ++(2,-1);
\fill[black!22] (22,-22) rectangle ++(2,-1);
\fill[black!22] (25,-22) rectangle ++(2,-1);
\fill[black!22] (29,-22) rectangle ++(2,-1);
\fill[black!22] (33,-22) rectangle ++(2,-1);
\fill[black!22] (37,-22) rectangle ++(2,-1);
\fill[black!22] (41,-22) rectangle ++(2,-1);
\fill[black!22] (45,-22) rectangle ++(2,-1);
\fill[black!22] (49,-22) rectangle ++(2,-1);
\fill[black!22] (53,-22) rectangle ++(2,-1);
\fill[black!22] (0,-23) rectangle ++(1,-1);
\fill[black!22] (3,-23) rectangle ++(2,-1);
\fill[black!22] (7,-23) rectangle ++(2,-1);
\fill[black!22] (11,-23) rectangle ++(2,-1);
\fill[black!22] (15,-23) rectangle ++(2,-1);
\fill[black!22] (19,-23) rectangle ++(2,-1);
\fill[black!22] (23,-23) rectangle ++(1,-1);
\fill[black!22] (26,-23) rectangle ++(2,-1);
\fill[black!22] (30,-23) rectangle ++(2,-1);
\fill[black!22] (34,-23) rectangle ++(2,-1);
\fill[black!22] (38,-23) rectangle ++(2,-1);
\fill[black!22] (42,-23) rectangle ++(2,-1);
\fill[black!22] (46,-23) rectangle ++(2,-1);
\fill[black!22] (50,-23) rectangle ++(2,-1);
\fill[black!22] (54,-23) rectangle ++(2,-1);
\fill[black!22] (0,-24) rectangle ++(2,-1);
\fill[black!22] (4,-24) rectangle ++(2,-1);
\fill[black!22] (8,-24) rectangle ++(2,-1);
\fill[black!22] (12,-24) rectangle ++(2,-1);
\fill[black!22] (16,-24) rectangle ++(2,-1);
\fill[black!22] (20,-24) rectangle ++(2,-1);
\fill[black!22] (24,-24) rectangle ++(2,-1);
\fill[black!22] (28,-24) rectangle ++(1,-1);
\fill[black!22] (31,-24) rectangle ++(2,-1);
\fill[black!22] (35,-24) rectangle ++(2,-1);
\fill[black!22] (39,-24) rectangle ++(2,-1);
\fill[black!22] (43,-24) rectangle ++(2,-1);
\fill[black!22] (47,-24) rectangle ++(2,-1);
\fill[black!22] (51,-24) rectangle ++(2,-1);
\fill[black!22] (55,-24) rectangle ++(1,-1);
\fill[black!22] (1,-25) rectangle ++(2,-1);
\fill[black!22] (5,-25) rectangle ++(2,-1);
\fill[black!22] (9,-25) rectangle ++(2,-1);
\fill[black!22] (13,-25) rectangle ++(2,-1);
\fill[black!22] (17,-25) rectangle ++(2,-1);
\fill[black!22] (21,-25) rectangle ++(2,-1);
\fill[black!22] (25,-25) rectangle ++(2,-1);
\fill[black!22] (28,-25) rectangle ++(2,-1);
\fill[black!22] (32,-25) rectangle ++(2,-1);
\fill[black!22] (36,-25) rectangle ++(2,-1);
\fill[black!22] (40,-25) rectangle ++(2,-1);
\fill[black!22] (44,-25) rectangle ++(2,-1);
\fill[black!22] (48,-25) rectangle ++(2,-1);
\fill[black!22] (52,-25) rectangle ++(2,-1);
\fill[black!22] (2,-26) rectangle ++(2,-1);
\fill[black!22] (6,-26) rectangle ++(2,-1);
\fill[black!22] (10,-26) rectangle ++(2,-1);
\fill[black!22] (14,-26) rectangle ++(2,-1);
\fill[black!22] (18,-26) rectangle ++(2,-1);
\fill[black!22] (22,-26) rectangle ++(2,-1);
\fill[black!22] (26,-26) rectangle ++(2,-1);
\fill[black!22] (29,-26) rectangle ++(2,-1);
\fill[black!22] (33,-26) rectangle ++(2,-1);
\fill[black!22] (37,-26) rectangle ++(2,-1);
\fill[black!22] (41,-26) rectangle ++(2,-1);
\fill[black!22] (45,-26) rectangle ++(2,-1);
\fill[black!22] (49,-26) rectangle ++(2,-1);
\fill[black!22] (53,-26) rectangle ++(2,-1);
\fill[black!22] (0,-27) rectangle ++(1,-1);
\fill[black!22] (3,-27) rectangle ++(2,-1);
\fill[black!22] (7,-27) rectangle ++(2,-1);
\fill[black!22] (11,-27) rectangle ++(2,-1);
\fill[black!22] (15,-27) rectangle ++(2,-1);
\fill[black!22] (19,-27) rectangle ++(2,-1);
\fill[black!22] (23,-27) rectangle ++(2,-1);
\fill[black!22] (27,-27) rectangle ++(1,-1);
\fill[black!22] (30,-27) rectangle ++(2,-1);
\fill[black!22] (34,-27) rectangle ++(2,-1);
\fill[black!22] (38,-27) rectangle ++(2,-1);
\fill[black!22] (42,-27) rectangle ++(2,-1);
\fill[black!22] (46,-27) rectangle ++(2,-1);
\fill[black!22] (50,-27) rectangle ++(2,-1);
\fill[black!22] (54,-27) rectangle ++(2,-1);
\fill[black!22] (0,-28) rectangle ++(2,-1);
\fill[black!22] (4,-28) rectangle ++(2,-1);
\fill[black!22] (8,-28) rectangle ++(2,-1);
\fill[black!22] (12,-28) rectangle ++(2,-1);
\fill[black!22] (16,-28) rectangle ++(2,-1);
\fill[black!22] (20,-28) rectangle ++(2,-1);
\fill[black!22] (24,-28) rectangle ++(2,-1);
\fill[black!22] (28,-28) rectangle ++(2,-1);
\fill[black!22] (32,-28) rectangle ++(1,-1);
\fill[black!22] (35,-28) rectangle ++(2,-1);
\fill[black!22] (39,-28) rectangle ++(2,-1);
\fill[black!22] (43,-28) rectangle ++(2,-1);
\fill[black!22] (47,-28) rectangle ++(2,-1);
\fill[black!22] (51,-28) rectangle ++(2,-1);
\fill[black!22] (55,-28) rectangle ++(1,-1);
\fill[black!22] (1,-29) rectangle ++(2,-1);
\fill[black!22] (5,-29) rectangle ++(2,-1);
\fill[black!22] (9,-29) rectangle ++(2,-1);
\fill[black!22] (13,-29) rectangle ++(2,-1);
\fill[black!22] (17,-29) rectangle ++(2,-1);
\fill[black!22] (21,-29) rectangle ++(2,-1);
\fill[black!22] (25,-29) rectangle ++(2,-1);
\fill[black!22] (29,-29) rectangle ++(2,-1);
\fill[black!22] (32,-29) rectangle ++(2,-1);
\fill[black!22] (36,-29) rectangle ++(2,-1);
\fill[black!22] (40,-29) rectangle ++(2,-1);
\fill[black!22] (44,-29) rectangle ++(2,-1);
\fill[black!22] (48,-29) rectangle ++(2,-1);
\fill[black!22] (52,-29) rectangle ++(2,-1);
\fill[black!22] (2,-30) rectangle ++(2,-1);
\fill[black!22] (6,-30) rectangle ++(2,-1);
\fill[black!22] (10,-30) rectangle ++(2,-1);
\fill[black!22] (14,-30) rectangle ++(2,-1);
\fill[black!22] (18,-30) rectangle ++(2,-1);
\fill[black!22] (22,-30) rectangle ++(2,-1);
\fill[black!22] (26,-30) rectangle ++(2,-1);
\fill[black!22] (30,-30) rectangle ++(2,-1);
\fill[black!22] (33,-30) rectangle ++(2,-1);
\fill[black!22] (37,-30) rectangle ++(2,-1);
\fill[black!22] (41,-30) rectangle ++(2,-1);
\fill[black!22] (45,-30) rectangle ++(2,-1);
\fill[black!22] (49,-30) rectangle ++(2,-1);
\fill[black!22] (53,-30) rectangle ++(2,-1);
\fill[black!22] (0,-31) rectangle ++(1,-1);
\fill[black!22] (3,-31) rectangle ++(2,-1);
\fill[black!22] (7,-31) rectangle ++(2,-1);
\fill[black!22] (11,-31) rectangle ++(2,-1);
\fill[black!22] (15,-31) rectangle ++(2,-1);
\fill[black!22] (19,-31) rectangle ++(2,-1);
\fill[black!22] (23,-31) rectangle ++(2,-1);
\fill[black!22] (27,-31) rectangle ++(2,-1);
\fill[black!22] (31,-31) rectangle ++(1,-1);
\fill[black!22] (34,-31) rectangle ++(2,-1);
\fill[black!22] (38,-31) rectangle ++(2,-1);
\fill[black!22] (42,-31) rectangle ++(2,-1);
\fill[black!22] (46,-31) rectangle ++(2,-1);
\fill[black!22] (50,-31) rectangle ++(2,-1);
\fill[black!22] (54,-31) rectangle ++(2,-1);
\fill[black!22] (0,-32) rectangle ++(2,-1);
\fill[black!22] (4,-32) rectangle ++(2,-1);
\fill[black!22] (8,-32) rectangle ++(2,-1);
\fill[black!22] (12,-32) rectangle ++(2,-1);
\fill[black!22] (16,-32) rectangle ++(2,-1);
\fill[black!22] (20,-32) rectangle ++(2,-1);
\fill[black!22] (24,-32) rectangle ++(2,-1);
\fill[black!22] (28,-32) rectangle ++(2,-1);
\fill[black!22] (32,-32) rectangle ++(2,-1);
\fill[black!22] (36,-32) rectangle ++(1,-1);
\fill[black!22] (39,-32) rectangle ++(2,-1);
\fill[black!22] (43,-32) rectangle ++(2,-1);
\fill[black!22] (47,-32) rectangle ++(2,-1);
\fill[black!22] (51,-32) rectangle ++(2,-1);
\fill[black!22] (55,-32) rectangle ++(1,-1);
\fill[black!22] (1,-33) rectangle ++(2,-1);
\fill[black!22] (5,-33) rectangle ++(2,-1);
\fill[black!22] (9,-33) rectangle ++(2,-1);
\fill[black!22] (13,-33) rectangle ++(2,-1);
\fill[black!22] (17,-33) rectangle ++(2,-1);
\fill[black!22] (21,-33) rectangle ++(2,-1);
\fill[black!22] (25,-33) rectangle ++(2,-1);
\fill[black!22] (29,-33) rectangle ++(2,-1);
\fill[black!22] (33,-33) rectangle ++(2,-1);
\fill[black!22] (36,-33) rectangle ++(2,-1);
\fill[black!22] (40,-33) rectangle ++(2,-1);
\fill[black!22] (44,-33) rectangle ++(2,-1);
\fill[black!22] (48,-33) rectangle ++(2,-1);
\fill[black!22] (52,-33) rectangle ++(2,-1);
\fill[black!22] (2,-34) rectangle ++(2,-1);
\fill[black!22] (6,-34) rectangle ++(2,-1);
\fill[black!22] (10,-34) rectangle ++(2,-1);
\fill[black!22] (14,-34) rectangle ++(2,-1);
\fill[black!22] (18,-34) rectangle ++(2,-1);
\fill[black!22] (22,-34) rectangle ++(2,-1);
\fill[black!22] (26,-34) rectangle ++(2,-1);
\fill[black!22] (30,-34) rectangle ++(2,-1);
\fill[black!22] (34,-34) rectangle ++(2,-1);
\fill[black!22] (37,-34) rectangle ++(2,-1);
\fill[black!22] (41,-34) rectangle ++(2,-1);
\fill[black!22] (45,-34) rectangle ++(2,-1);
\fill[black!22] (49,-34) rectangle ++(2,-1);
\fill[black!22] (53,-34) rectangle ++(2,-1);
\fill[black!22] (0,-35) rectangle ++(1,-1);
\fill[black!22] (3,-35) rectangle ++(2,-1);
\fill[black!22] (7,-35) rectangle ++(2,-1);
\fill[black!22] (11,-35) rectangle ++(2,-1);
\fill[black!22] (15,-35) rectangle ++(2,-1);
\fill[black!22] (19,-35) rectangle ++(2,-1);
\fill[black!22] (23,-35) rectangle ++(2,-1);
\fill[black!22] (27,-35) rectangle ++(2,-1);
\fill[black!22] (31,-35) rectangle ++(2,-1);
\fill[black!22] (35,-35) rectangle ++(1,-1);
\fill[black!22] (38,-35) rectangle ++(2,-1);
\fill[black!22] (42,-35) rectangle ++(2,-1);
\fill[black!22] (46,-35) rectangle ++(2,-1);
\fill[black!22] (50,-35) rectangle ++(2,-1);
\fill[black!22] (54,-35) rectangle ++(2,-1);
\fill[black!22] (0,-36) rectangle ++(2,-1);
\fill[black!22] (4,-36) rectangle ++(2,-1);
\fill[black!22] (8,-36) rectangle ++(2,-1);
\fill[black!22] (12,-36) rectangle ++(2,-1);
\fill[black!22] (16,-36) rectangle ++(2,-1);
\fill[black!22] (20,-36) rectangle ++(2,-1);
\fill[black!22] (24,-36) rectangle ++(2,-1);
\fill[black!22] (28,-36) rectangle ++(2,-1);
\fill[black!22] (32,-36) rectangle ++(2,-1);
\fill[black!22] (36,-36) rectangle ++(2,-1);
\fill[black!22] (40,-36) rectangle ++(1,-1);
\fill[black!22] (43,-36) rectangle ++(2,-1);
\fill[black!22] (47,-36) rectangle ++(2,-1);
\fill[black!22] (51,-36) rectangle ++(2,-1);
\fill[black!22] (55,-36) rectangle ++(1,-1);
\fill[black!22] (1,-37) rectangle ++(2,-1);
\fill[black!22] (5,-37) rectangle ++(2,-1);
\fill[black!22] (9,-37) rectangle ++(2,-1);
\fill[black!22] (13,-37) rectangle ++(2,-1);
\fill[black!22] (17,-37) rectangle ++(2,-1);
\fill[black!22] (21,-37) rectangle ++(2,-1);
\fill[black!22] (25,-37) rectangle ++(2,-1);
\fill[black!22] (29,-37) rectangle ++(2,-1);
\fill[black!22] (33,-37) rectangle ++(2,-1);
\fill[black!22] (37,-37) rectangle ++(2,-1);
\fill[black!22] (40,-37) rectangle ++(2,-1);
\fill[black!22] (44,-37) rectangle ++(2,-1);
\fill[black!22] (48,-37) rectangle ++(2,-1);
\fill[black!22] (52,-37) rectangle ++(2,-1);
\fill[black!22] (2,-38) rectangle ++(2,-1);
\fill[black!22] (6,-38) rectangle ++(2,-1);
\fill[black!22] (10,-38) rectangle ++(2,-1);
\fill[black!22] (14,-38) rectangle ++(2,-1);
\fill[black!22] (18,-38) rectangle ++(2,-1);
\fill[black!22] (22,-38) rectangle ++(2,-1);
\fill[black!22] (26,-38) rectangle ++(2,-1);
\fill[black!22] (30,-38) rectangle ++(2,-1);
\fill[black!22] (34,-38) rectangle ++(2,-1);
\fill[black!22] (38,-38) rectangle ++(2,-1);
\fill[black!22] (41,-38) rectangle ++(2,-1);
\fill[black!22] (45,-38) rectangle ++(2,-1);
\fill[black!22] (49,-38) rectangle ++(2,-1);
\fill[black!22] (53,-38) rectangle ++(2,-1);
\fill[black!22] (0,-39) rectangle ++(1,-1);
\fill[black!22] (3,-39) rectangle ++(2,-1);
\fill[black!22] (7,-39) rectangle ++(2,-1);
\fill[black!22] (11,-39) rectangle ++(2,-1);
\fill[black!22] (15,-39) rectangle ++(2,-1);
\fill[black!22] (19,-39) rectangle ++(2,-1);
\fill[black!22] (23,-39) rectangle ++(2,-1);
\fill[black!22] (27,-39) rectangle ++(2,-1);
\fill[black!22] (31,-39) rectangle ++(2,-1);
\fill[black!22] (35,-39) rectangle ++(2,-1);
\fill[black!22] (39,-39) rectangle ++(1,-1);
\fill[black!22] (42,-39) rectangle ++(2,-1);
\fill[black!22] (46,-39) rectangle ++(2,-1);
\fill[black!22] (50,-39) rectangle ++(2,-1);
\fill[black!22] (54,-39) rectangle ++(2,-1);
\fill[black!22] (0,-40) rectangle ++(2,-1);
\fill[black!22] (4,-40) rectangle ++(2,-1);
\fill[black!22] (8,-40) rectangle ++(2,-1);
\fill[black!22] (12,-40) rectangle ++(2,-1);
\fill[black!22] (16,-40) rectangle ++(2,-1);
\fill[black!22] (20,-40) rectangle ++(2,-1);
\fill[black!22] (24,-40) rectangle ++(2,-1);
\fill[black!22] (28,-40) rectangle ++(2,-1);
\fill[black!22] (32,-40) rectangle ++(2,-1);
\fill[black!22] (36,-40) rectangle ++(2,-1);
\fill[black!22] (40,-40) rectangle ++(2,-1);
\fill[black!22] (44,-40) rectangle ++(1,-1);
\fill[black!22] (47,-40) rectangle ++(2,-1);
\fill[black!22] (51,-40) rectangle ++(2,-1);
\fill[black!22] (55,-40) rectangle ++(1,-1);
\fill[black!22] (1,-41) rectangle ++(2,-1);
\fill[black!22] (5,-41) rectangle ++(2,-1);
\fill[black!22] (9,-41) rectangle ++(2,-1);
\fill[black!22] (13,-41) rectangle ++(2,-1);
\fill[black!22] (17,-41) rectangle ++(2,-1);
\fill[black!22] (21,-41) rectangle ++(2,-1);
\fill[black!22] (25,-41) rectangle ++(2,-1);
\fill[black!22] (29,-41) rectangle ++(2,-1);
\fill[black!22] (33,-41) rectangle ++(2,-1);
\fill[black!22] (37,-41) rectangle ++(2,-1);
\fill[black!22] (41,-41) rectangle ++(2,-1);
\fill[black!22] (44,-41) rectangle ++(2,-1);
\fill[black!22] (48,-41) rectangle ++(2,-1);
\fill[black!22] (52,-41) rectangle ++(2,-1);
\fill[black!22] (2,-42) rectangle ++(2,-1);
\fill[black!22] (6,-42) rectangle ++(2,-1);
\fill[black!22] (10,-42) rectangle ++(2,-1);
\fill[black!22] (14,-42) rectangle ++(2,-1);
\fill[black!22] (18,-42) rectangle ++(2,-1);
\fill[black!22] (22,-42) rectangle ++(2,-1);
\fill[black!22] (26,-42) rectangle ++(2,-1);
\fill[black!22] (30,-42) rectangle ++(2,-1);
\fill[black!22] (34,-42) rectangle ++(2,-1);
\fill[black!22] (38,-42) rectangle ++(2,-1);
\fill[black!22] (42,-42) rectangle ++(2,-1);
\fill[black!22] (45,-42) rectangle ++(2,-1);
\fill[black!22] (49,-42) rectangle ++(2,-1);
\fill[black!22] (53,-42) rectangle ++(2,-1);
\fill[black!22] (0,-43) rectangle ++(1,-1);
\fill[black!22] (3,-43) rectangle ++(2,-1);
\fill[black!22] (7,-43) rectangle ++(2,-1);
\fill[black!22] (11,-43) rectangle ++(2,-1);
\fill[black!22] (15,-43) rectangle ++(2,-1);
\fill[black!22] (19,-43) rectangle ++(2,-1);
\fill[black!22] (23,-43) rectangle ++(2,-1);
\fill[black!22] (27,-43) rectangle ++(2,-1);
\fill[black!22] (31,-43) rectangle ++(2,-1);
\fill[black!22] (35,-43) rectangle ++(2,-1);
\fill[black!22] (39,-43) rectangle ++(2,-1);
\fill[black!22] (43,-43) rectangle ++(1,-1);
\fill[black!22] (46,-43) rectangle ++(2,-1);
\fill[black!22] (50,-43) rectangle ++(2,-1);
\fill[black!22] (54,-43) rectangle ++(2,-1);
\fill[black!22] (0,-44) rectangle ++(2,-1);
\fill[black!22] (4,-44) rectangle ++(2,-1);
\fill[black!22] (8,-44) rectangle ++(2,-1);
\fill[black!22] (12,-44) rectangle ++(2,-1);
\fill[black!22] (16,-44) rectangle ++(2,-1);
\fill[black!22] (20,-44) rectangle ++(2,-1);
\fill[black!22] (24,-44) rectangle ++(2,-1);
\fill[black!22] (28,-44) rectangle ++(2,-1);
\fill[black!22] (32,-44) rectangle ++(2,-1);
\fill[black!22] (36,-44) rectangle ++(2,-1);
\fill[black!22] (40,-44) rectangle ++(2,-1);
\fill[black!22] (44,-44) rectangle ++(2,-1);
\fill[black!22] (48,-44) rectangle ++(1,-1);
\fill[black!22] (51,-44) rectangle ++(2,-1);
\fill[black!22] (55,-44) rectangle ++(1,-1);
\fill[black!22] (1,-45) rectangle ++(2,-1);
\fill[black!22] (5,-45) rectangle ++(2,-1);
\fill[black!22] (9,-45) rectangle ++(2,-1);
\fill[black!22] (13,-45) rectangle ++(2,-1);
\fill[black!22] (17,-45) rectangle ++(2,-1);
\fill[black!22] (21,-45) rectangle ++(2,-1);
\fill[black!22] (25,-45) rectangle ++(2,-1);
\fill[black!22] (29,-45) rectangle ++(2,-1);
\fill[black!22] (33,-45) rectangle ++(2,-1);
\fill[black!22] (37,-45) rectangle ++(2,-1);
\fill[black!22] (41,-45) rectangle ++(2,-1);
\fill[black!22] (45,-45) rectangle ++(2,-1);
\fill[black!22] (48,-45) rectangle ++(2,-1);
\fill[black!22] (52,-45) rectangle ++(2,-1);
\fill[black!22] (2,-46) rectangle ++(2,-1);
\fill[black!22] (6,-46) rectangle ++(2,-1);
\fill[black!22] (10,-46) rectangle ++(2,-1);
\fill[black!22] (14,-46) rectangle ++(2,-1);
\fill[black!22] (18,-46) rectangle ++(2,-1);
\fill[black!22] (22,-46) rectangle ++(2,-1);
\fill[black!22] (26,-46) rectangle ++(2,-1);
\fill[black!22] (30,-46) rectangle ++(2,-1);
\fill[black!22] (34,-46) rectangle ++(2,-1);
\fill[black!22] (38,-46) rectangle ++(2,-1);
\fill[black!22] (42,-46) rectangle ++(2,-1);
\fill[black!22] (46,-46) rectangle ++(2,-1);
\fill[black!22] (49,-46) rectangle ++(2,-1);
\fill[black!22] (53,-46) rectangle ++(2,-1);
\fill[black!22] (0,-47) rectangle ++(1,-1);
\fill[black!22] (3,-47) rectangle ++(2,-1);
\fill[black!22] (7,-47) rectangle ++(2,-1);
\fill[black!22] (11,-47) rectangle ++(2,-1);
\fill[black!22] (15,-47) rectangle ++(2,-1);
\fill[black!22] (19,-47) rectangle ++(2,-1);
\fill[black!22] (23,-47) rectangle ++(2,-1);
\fill[black!22] (27,-47) rectangle ++(2,-1);
\fill[black!22] (31,-47) rectangle ++(2,-1);
\fill[black!22] (35,-47) rectangle ++(2,-1);
\fill[black!22] (39,-47) rectangle ++(2,-1);
\fill[black!22] (43,-47) rectangle ++(2,-1);
\fill[black!22] (47,-47) rectangle ++(1,-1);
\fill[black!22] (50,-47) rectangle ++(2,-1);
\fill[black!22] (54,-47) rectangle ++(2,-1);
\fill[black!22] (0,-48) rectangle ++(2,-1);
\fill[black!22] (4,-48) rectangle ++(2,-1);
\fill[black!22] (8,-48) rectangle ++(2,-1);
\fill[black!22] (12,-48) rectangle ++(2,-1);
\fill[black!22] (16,-48) rectangle ++(2,-1);
\fill[black!22] (20,-48) rectangle ++(2,-1);
\fill[black!22] (24,-48) rectangle ++(2,-1);
\fill[black!22] (28,-48) rectangle ++(2,-1);
\fill[black!22] (32,-48) rectangle ++(2,-1);
\fill[black!22] (36,-48) rectangle ++(2,-1);
\fill[black!22] (40,-48) rectangle ++(2,-1);
\fill[black!22] (44,-48) rectangle ++(2,-1);
\fill[black!22] (48,-48) rectangle ++(2,-1);
\fill[black!22] (52,-48) rectangle ++(2,-1);
\fill[black!22] (1,-49) rectangle ++(2,-1);
\fill[black!22] (5,-49) rectangle ++(2,-1);
\fill[black!22] (9,-49) rectangle ++(2,-1);
\fill[black!22] (13,-49) rectangle ++(2,-1);
\fill[black!22] (17,-49) rectangle ++(2,-1);
\fill[black!22] (21,-49) rectangle ++(2,-1);
\fill[black!22] (25,-49) rectangle ++(2,-1);
\fill[black!22] (29,-49) rectangle ++(2,-1);
\fill[black!22] (33,-49) rectangle ++(2,-1);
\fill[black!22] (37,-49) rectangle ++(2,-1);
\fill[black!22] (41,-49) rectangle ++(2,-1);
\fill[black!22] (45,-49) rectangle ++(2,-1);
\fill[black!22] (49,-49) rectangle ++(2,-1);
\fill[black!22] (52,-49) rectangle ++(1,-1);
\fill[black!22] (55,-49) rectangle ++(1,-1);
\fill[black!22] (2,-50) rectangle ++(2,-1);
\fill[black!22] (6,-50) rectangle ++(2,-1);
\fill[black!22] (10,-50) rectangle ++(2,-1);
\fill[black!22] (14,-50) rectangle ++(2,-1);
\fill[black!22] (18,-50) rectangle ++(2,-1);
\fill[black!22] (22,-50) rectangle ++(2,-1);
\fill[black!22] (26,-50) rectangle ++(2,-1);
\fill[black!22] (30,-50) rectangle ++(2,-1);
\fill[black!22] (34,-50) rectangle ++(2,-1);
\fill[black!22] (38,-50) rectangle ++(2,-1);
\fill[black!22] (42,-50) rectangle ++(2,-1);
\fill[black!22] (46,-50) rectangle ++(2,-1);
\fill[black!22] (50,-50) rectangle ++(2,-1);
\fill[black!22] (53,-50) rectangle ++(2,-1);
\fill[black!22] (0,-51) rectangle ++(1,-1);
\fill[black!22] (3,-51) rectangle ++(2,-1);
\fill[black!22] (7,-51) rectangle ++(2,-1);
\fill[black!22] (11,-51) rectangle ++(2,-1);
\fill[black!22] (15,-51) rectangle ++(2,-1);
\fill[black!22] (19,-51) rectangle ++(2,-1);
\fill[black!22] (23,-51) rectangle ++(2,-1);
\fill[black!22] (27,-51) rectangle ++(2,-1);
\fill[black!22] (31,-51) rectangle ++(2,-1);
\fill[black!22] (35,-51) rectangle ++(2,-1);
\fill[black!22] (39,-51) rectangle ++(2,-1);
\fill[black!22] (43,-51) rectangle ++(2,-1);
\fill[black!22] (47,-51) rectangle ++(2,-1);
\fill[black!22] (51,-51) rectangle ++(1,-1);
\fill[black!22] (53,-51) rectangle ++(2,-1);
\fill[black!22] (0,-52) rectangle ++(2,-1);
\fill[black!22] (4,-52) rectangle ++(2,-1);
\fill[black!22] (8,-52) rectangle ++(2,-1);
\fill[black!22] (12,-52) rectangle ++(2,-1);
\fill[black!22] (16,-52) rectangle ++(2,-1);
\fill[black!22] (20,-52) rectangle ++(2,-1);
\fill[black!22] (24,-52) rectangle ++(2,-1);
\fill[black!22] (28,-52) rectangle ++(2,-1);
\fill[black!22] (32,-52) rectangle ++(2,-1);
\fill[black!22] (36,-52) rectangle ++(2,-1);
\fill[black!22] (40,-52) rectangle ++(2,-1);
\fill[black!22] (44,-52) rectangle ++(2,-1);
\fill[black!22] (48,-52) rectangle ++(2,-1);
\fill[black!22] (52,-52) rectangle ++(1,-1);
\fill[black!22] (55,-52) rectangle ++(1,-1);
\fill[black!22] (1,-53) rectangle ++(2,-1);
\fill[black!22] (5,-53) rectangle ++(2,-1);
\fill[black!22] (9,-53) rectangle ++(2,-1);
\fill[black!22] (13,-53) rectangle ++(2,-1);
\fill[black!22] (17,-53) rectangle ++(2,-1);
\fill[black!22] (21,-53) rectangle ++(2,-1);
\fill[black!22] (25,-53) rectangle ++(2,-1);
\fill[black!22] (29,-53) rectangle ++(2,-1);
\fill[black!22] (33,-53) rectangle ++(2,-1);
\fill[black!22] (37,-53) rectangle ++(2,-1);
\fill[black!22] (41,-53) rectangle ++(2,-1);
\fill[black!22] (45,-53) rectangle ++(2,-1);
\fill[black!22] (49,-53) rectangle ++(2,-1);
\fill[black!22] (53,-53) rectangle ++(2,-1);
\fill[black!22] (2,-54) rectangle ++(2,-1);
\fill[black!22] (6,-54) rectangle ++(2,-1);
\fill[black!22] (10,-54) rectangle ++(2,-1);
\fill[black!22] (14,-54) rectangle ++(2,-1);
\fill[black!22] (18,-54) rectangle ++(2,-1);
\fill[black!22] (22,-54) rectangle ++(2,-1);
\fill[black!22] (26,-54) rectangle ++(2,-1);
\fill[black!22] (30,-54) rectangle ++(2,-1);
\fill[black!22] (34,-54) rectangle ++(2,-1);
\fill[black!22] (38,-54) rectangle ++(2,-1);
\fill[black!22] (42,-54) rectangle ++(2,-1);
\fill[black!22] (46,-54) rectangle ++(2,-1);
\fill[black!22] (50,-54) rectangle ++(2,-1);
\fill[black!22] (54,-54) rectangle ++(2,-1);
\fill[black!22] (0,-55) rectangle ++(1,-1);
\fill[black!22] (3,-55) rectangle ++(2,-1);
\fill[black!22] (7,-55) rectangle ++(2,-1);
\fill[black!22] (11,-55) rectangle ++(2,-1);
\fill[black!22] (15,-55) rectangle ++(2,-1);
\fill[black!22] (19,-55) rectangle ++(2,-1);
\fill[black!22] (23,-55) rectangle ++(2,-1);
\fill[black!22] (27,-55) rectangle ++(2,-1);
\fill[black!22] (31,-55) rectangle ++(2,-1);
\fill[black!22] (35,-55) rectangle ++(2,-1);
\fill[black!22] (39,-55) rectangle ++(2,-1);
\fill[black!22] (43,-55) rectangle ++(2,-1);
\fill[black!22] (47,-55) rectangle ++(2,-1);
\fill[black!22] (51,-55) rectangle ++(2,-1);
\fill[black!22] (55,-55) rectangle ++(1,-1);
\foreach \x/\y in {4/0,5/0,54/0,55/0,54/1,55/1,53/2,0/3,52/3,11/4,51/4,4/5,10/5,50/5,7/6,49/6,4/7,48/7,15/8,47/8,14/9,46/9,11/10,45/10,8/11,44/11,19/12,43/12,18/13,42/13,15/14,41/14,12/15,40/15,23/16,39/16,22/17,38/17,19/18,37/18,16/19,36/19,35/20,34/21,21/22,27/22,33/22,22/23,26/23,32/23,31/24,30/25,25/26,29/26,26/27,28/27,27/28,33/28,26/29,28/29,32/29,25/30,29/30,24/31,23/32,39/32,22/33,32/33,38/33,21/34,33/34,20/35,19/36,37/36,43/36,18/37,42/37,17/38,16/39,36/39,15/40,41/40,47/40,14/41,46/41,13/42,12/43,40/43,11/44,45/44,51/44,10/45,50/45,9/46,8/47,44/47,7/48,49/48,6/49,5/50,55/50,4/51,48/51,50/51,55/51,3/52,2/53,0/54,1/54,0/55,1/55,52/55} \fill (\x+0.5,-\y-0.5) circle (0.32);
\draw (0,0) rectangle (56,-56); \draw[dashed] (28,0)--(28,-56) (0,-28)--(56,-28);
\end{tikzpicture}
\caption{The puzzle with $112$ clues for $N=56$. Grey cells are ones, white cells are zeros, and the dots mark the clues.}\label{fig:board}
\end{figure}

\subsection{The clues} The $N$ cells of the antidiagonals of the upper right and the lower left square are clues, together with two more cells at the outer end of each of these squares. In the lower right part there are
$4$ clues for each period of the band, and a few more near the two ends. Their mirror images are clues, too. The total is $2N$, or $2N-2$ if $N\equiv6\pmod8$. In all cases it is at most $2N=4n$.

\subsection{Uniqueness}\label{sec:unique} First, the two squares with stripes are determined.

\begin{lemma}\label{lem:chain}
Let $m\ge2$ and let $A$ be an $m\times m$ matrix with entries $0,1$ and indices $0,\dots,m-1$, without three equal consecutive entries in a row or column. If $A(k,k)=g(2k)$ for all $k$, and $A(u,v)=g(u+v)$ for $\{u,v\}=\{m-2,m-1\}$, then $A(u,v)=g(u+v)$ for all $u,v$.
\end{lemma}

\begin{proof}
Note that $g(k)=g(k+1)$ for even $k$ and $g(k+2)\ne g(k)$ for all $k$. So if $A(u,v)=g(u+v)$ is known for two adjacent cells, and the smaller of the two values of $u+v$ is even, then the two entries are equal, and the next cell of the line on either side has the other value, which is again the value of $g$.
First let $|u-v|=1$. For $k=m-3,m-4,\dots,0$, suppose that $A(k+1,k+2)$ and $A(k+2,k+1)$ are known. Then $(k+1,k+1)$ and $(k+2,k+1)$ have sums of indices $2k+2$ and $2k+3$, so $A(k,k+1)$ is determined by column $k+1$; likewise $A(k+1,k)$ by row $k+1$. Now let $v-u=d\ge2$ and suppose that all cells at smaller distance from the diagonal are known. If $u+v$ is even,
the cells $(u,v-2)$ and $(u,v-1)$ determine $A(u,v)$; if $u+v$ is odd, the cells $(u+1,v)$ and $(u+2,v)$ do. The case $u-v\ge2$ is symmetric.
\end{proof}

The lower right part is then determined step by step from the centre to the corner. Each step looks at a window of the grid in which the entries of the first lines are known and shows that the next four rows and the next four columns of the part are determined. The deductions inside the window are of three kinds: three consecutive cells are not equal; if all ones (or all zeros) of a line are known, the
rest of the line is known; and if exactly three consecutive cells of a line are unknown, they are determined when only one filling is compatible with the sum of the line and with the rule on three cells. The last two kinds need the entries of the line outside the window. On one side they are known from the earlier steps or from the two squares. On the other side they lie in the stripes, and there is a fourth kind of deduction: if the parts of two consecutive lines outside the window are known, and so are the last two entries of the next line inside the window, then the rule on three cells determines the part of that line outside the window, one cell after another. As the band is periodic, one window of size $16\times16$ is enough for all steps in the middle. There is also one window of size $20\times20$ for the beginning, and one window, with $22$ or $23$ rows and between $22$ and $27$ columns, for each of the two forms of the end; all this for both parities of $n$. This makes $8$ lists of deductions, which are checked by a small program proved correct in Lean. By symmetry the upper left part is determined as well. The rule that rows and columns are
different is not needed for uniqueness, so the clues even determine the grid among all grids with the first two properties.

\subsection{Validity} That the grid satisfies the rules is checked directly for $5\le t\le10$. For larger $t$, the grid arises from the previous one by inserting four rows and four columns in each half, in which the new cells of a line outside the band have the pattern $0011$ up to rotation. Lean proves by induction that the rules remain satisfied; the positions of the insertion can be chosen away from any given pair of lines.

As a check that does not depend on Lean, the program \lean{small/board.py} reads the definition of the grid and confirms with a SAT solver that the puzzles with $56\le N\le102$ have exactly one solution.

\section{Open questions}
\begin{enumerate}
\item What is $\lim a(n)/n$, if it exists? We know only that all limit points are in $[\frac12+\frac1{2\cdot10^9},4]$. Khoruzhii's tentative intuition is that the limit is $2$.
\item Is $a(n)<4n-8$ for all $n>3$, as suggested by Khoruzhii's remark? Is there a family of puzzles with at most $cn$ clues for some $c<4$? For $n\le10$ about $2n$ clues are enough, but the only construction that we have for all large $n$ needs about $4n$.
\item Is there a constant clearly above $\frac12$ that can replace the coefficient in Theorem~\ref{thm:above}? Our proof loses a lot in the choice of $\eta$ and in the two cases, and we have not tried to optimise it.
\end{enumerate}

\section{The Lean formalization}\label{sec:lean}

The repository \url{https://github.com/rmorita-research/takuzu-minimum-clues} contains the Lean~4 proofs (Lean 4.37.1 with Mathlib). The file \lean{Challenge.lean} has the definitions and the statements, without the proofs:
\begin{center}
\begin{tabular}{ll}
\toprule
here & Lean\\
\midrule
definition of $a(n)$ & \lean{Takuzu.IsTakuzu}, \lean{Takuzu.IsUniquePuzzle}, \lean{Takuzu.a}\\
Theorem~\ref{thm:upper}, existence & \lean{Takuzu.a_attained}\\
Theorem~\ref{thm:upper}, bound & \lean{Takuzu.a_le_four_mul}\\
Theorem~\ref{thm:lower} & \lean{Takuzu.two_mul_lt_four_mul_a}, \lean{Takuzu.half_le_a}\\
Theorem~\ref{thm:third} & \lean{Takuzu.le_three_mul_a}\\
Theorem~\ref{thm:above} & \lean{Takuzu.above_half_le_a}\\
linear growth & \lean{Takuzu.a_isTheta}\\
\bottomrule
\end{tabular}
\end{center}
In Lean, $a(n)$ is the infimum of a set of natural numbers, which would be $0$ for the empty set; \lean{a_attained} shows that the set is not empty for $n\ge1$. For $n=0$ the empty puzzle has exactly one solution, and $a(0)=0$.

Within the proof, Proposition~\ref{prop:two} is \lean{TakuzuHalf.two_boards}, Lemma~\ref{lem:line} is \lean{TakuzuHalf.line}, Lemma~\ref{lem:cert} is \lean{TakuzuHalf.cert_ok} with \lean{cert_0}, \lean{cert_step} and \lean{cert_end}, and Lemmas~\ref{lem:block}, \ref{lem:pair}, \ref{lem:gap} and~\ref{lem:greedy} are \lean{KF.block}, \lean{KF.win}, \lean{no_win} and \lean{greedy}
in the same namespace. The proof of Theorem~\ref{thm:above} is in the folder \lean{Takuzu/Above} and the namespace \lean{TakuzuAbove}: Lemma~\ref{lem:colour} is \lean{line2}, the colouring is \lean{colour}, the certificates are checked in \lean{okA0}, \dots, \lean{okA7} and \lean{okB0}, \dots, \lean{okB7}, the mixing is \lean{mixed}, Lemma~\ref{lem:gad} is \lean{gad_neg} and \lean{gad_pos}, and the two cases are \lean{case1} and \lean{case2}.
Lemma~\ref{lem:chain} is \lean{TakuzuBase.chain}. In the one-dimensional lemmas in Lean the rows are numbered from $3$, with $x_{-1}$ and $x_0$ as rows $1$ and $2$.

The proofs use only the axioms \lean{propext}, \lean{Classical.choice} and \lean{Quot.sound}; \lean{native_decide} 
is not used. Lean does not check Remark~\ref{rem:four}, Table~\ref{tab:small}, the known values of $a(n)$, the figure, the ranges of $n$ given after Theorem~\ref{thm:lower}, or the exact number of clues in Section~\ref{sec:upper}; for the latter it proves the bound~$4n$.

The formalization is registered in Palomar as PALOMAR-2027-01-04-000042, version~1~\cite{palomar}, from commit \texttt{c5ea780ff95a55a8f9ad53eec5b56bebae903e1a} of the repository. Registration involves a mechanical check of the proofs and an automated review by an AI system; it is not peer review.
The registered repository contains an earlier copy of this paper. It differs from the present one only in the date, in the remark on later searches in Section~\ref{sec:small}, in the wording of the second open question, in this paragraph, in the reference~\cite{palomar}, and in the statements on later questions to AI systems and on the scope of the reviews below.

\section*{Acknowledgements}
The question is due to Kirill Khoruzhii, whose values and remarks for small $n$ were a guide for this work. We thank the developers of Lean~4, Mathlib and the SAT solvers that were used.

\section*{Use of AI}
The mathematical arguments, the computations, the Lean code and this text were produced by AI systems at the request of the author.

Claude (Anthropic; Claude Opus~5.6 in Claude Code) found the construction for the upper bound, wrote all programs, the Lean code and the text, and found the arguments for the lower bounds of Theorems~\ref{thm:lower} and~\ref{thm:above}, using the earlier steps and the suggestion named below. ChatGPT (OpenAI; GPT-6.3 Astra) answered questions written by Claude and passed on by the author.
The idea of rebuilding a solution from copies and negated copies of its rows and columns, with free pairs that carry checkerboards and binary labels, is from its first answer on this question, which gave the coefficient $\frac14$; its second answer led to Theorem~\ref{thm:third}. A later answer, which gave the coefficient $\frac{12}{35}$, contains the step of applying the one-dimensional lemma first to the rows and then to the transpose of the resulting matrix $W$, as in the proof of Proposition~\ref{prop:two}. The same answer also cancels a run of kept rows in a longer run of empty rows; the blocks of eight in Section~\ref{sec:above} are a case of this. In a review of the proof for the coefficient $\frac12$ it found an error in an auxiliary
computation of an early draft. That computation is not used here.

After the first draft of this paper was written, further questions on puzzles with fewer than $4n$ clues, and on lower bounds for special families of grids, were put to ChatGPT, to Gemini (Google) and to Google's Antigravity. Nothing from their answers is used in this paper. One of Gemini's suggestions led to some of the later puzzles mentioned in Section~\ref{sec:small}.

The author chose the topic and the approach, and passed questions written by Claude to ChatGPT and its answers back. The author has not read the Lean code and does not claim to understand the proofs.

The suggestion to enumerate all patterns of rows by computer, instead of estimating them by hand, came from a friend of the author and was passed on by the author. It led to the finite check of Lemma~\ref{lem:cert} and to the certificates of Section~\ref{sec:colour}.

An earlier version, without Theorem~\ref{thm:above} and Section~\ref{sec:above}, was reviewed by two further AI agents, first by Claude Opus~5.6 and then by Claude Fable~5.2: the paper, the statements and the agreement with the Lean code. They found no mathematical error; their corrections to the text were applied. The new parts (Theorem~\ref{thm:above}, Section~\ref{sec:above} and the folder \lean{Takuzu/Above}) were then reviewed in the same way, first by Claude Opus~5.6 and then by Claude Fable~5.2. Neither found an error in the Lean statement. The first review found three places where the outline in Section~\ref{sec:above} did not describe the Lean proof correctly; they were corrected. The second review found no further error. The changes made after the registration, which are listed in Section~\ref{sec:lean}, were not part of these reviews. No human has reviewed the paper.

No human has checked the definitions, the proofs or the code. The correctness of the theorems rests on the Lean kernel.

\end{document}